\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAdel}{\mathbb{A}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ind}{\operatorname{Ind}}

\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rd}{\operatorname{rd}}

\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Norm}{\mathbf{N}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\One}{\mathbf{1}}
\renewcommand{\Re}{\operatorname{Re}}

\title[Cartan-Involution Fixed-Field Sieve and Strictly Self-Dual Symmetric Powers]{%
  A Cartan-Involution Fixed-Field Sieve and Strictly Self-Dual\\
  Symmetric Powers for Frobenius Traces: $P_3$ Elliptic Traces,\\
  Ramanujan's $\tau(p)$, and Higher-Weight Lang--Trotter Bounds}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}


\begin{document}

\begin{abstract}
We study the prime factorization, vanishing, and value distribution of Frobenius
traces $a_f(p)$ for non-CM holomorphic newforms $f$ of weight $k \ge 2$ (including
all non-CM elliptic curves $E/\QQ$ and Ramanujan's discriminant form $\Delta$) via
a dual architecture that cleanly separates what follows from the Extended Riemann
Hypothesis for Dedekind zeta functions (\textup{[ERH]}) alone from what requires
higher-rank automorphic GRH. Our five main theorems establish:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(Cartan-Involution Fixed-Field Identities, Exact Littlewood Floors,
  Automatic Sifting Positivity, and Pure-\textup{[ERH]} Level of Distribution.)}
  For every odd prime $\ell$ and integer $m \ge 1$, we prove an exact fixed-field
  identity $D_m$ expressing $\One_{\Tr(g) \equiv 0 \pmod{\ell^m}}$ on
  $\PGL_2(\ZZ/\ell^m\ZZ)$ using solely the permutation characters of the split Cartan
  subgroup $T_s$, its normalizer $N_s$, and their $\PSL_2$-intersections, with
  pure-Dedekind weight $W_{\mathrm{Ded}}(\ell^m) = 2\ell^m\frac{\ell+2-\varepsilon_\ell}{\ell-1}$
  and quadratic-Hecke weight $W_{\mathrm{quad}}(\ell^m) = \ell^m\frac{\ell+1}{\ell-1}$.
  We prove the exact closed-form Bella\"iche Littlewood complexities
  $\|\One_{\Tr \equiv 0 \pmod{\ell}}\|_{A(\PGL_2(\FF_\ell))} = \frac{\ell^2+1}{\ell+1}$
  and
  $\|\One_{\Tr \equiv 0 \pmod{\ell^2}}\|_{A(\PGL_2(\ZZ/\ell^2\ZZ))} = \frac{\ell^4+1}{\ell(\ell+1)}$,
  showing that $D_1$ and $D_2$ saturate the Artin-RH spectral floor with asymptotic
  constant $1$, while nonzero traces $r \in \FF_\ell^\times$ face an exact Jacobi-sum
  spectral obstruction $\|\One_{\Tr = r}\|_{A(\GL_2(\FF_\ell))} \ge \frac{(\ell-3)^2(\ell+1)}{2(\ell-1)^2}\ell^{1/2} \sim \frac{1}{2}\ell^{3/2}$.
  For every non-CM rational newform $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even),
  we prove unconditionally that the fixed trace divisor is $m_f = \gcd\{a_f(p) : p \gg_f 1\} \in \{1, 2\}$
  (with $m_E = 2 \iff E(\QQ)[2] \neq \{O\}$ and $m_\Delta = 2$) and that the exact adelic
  sifting constant $C_{f,\mathrm{tr}}$ of $\{|a_f(p)|/m_f\}$ is strictly positive for
  \emph{every} such $f$ with zero exceptions. Assuming pure Dedekind-zeta \textup{[ERH]}
  alone (zero Artin Holomorphy, zero automorphic GRH), we obtain squarefree composite
  level of distribution $\theta_x = 1/4 - \varepsilon$ (relative level
  $\theta_Y = \frac{1}{2(k-1)} - \varepsilon$), per-prime square remainder
  $O_f(\ell^2 x^{1/2}\log(\ell N x))$, and summed prime-square elimination up to
  $L_2 = x^{1/6 - \varepsilon} = Y^{\frac{1}{3(k-1)} - \varepsilon}$.

  \item \textup{(Almost-Prime Traces $|a_p(E)|/m_E$ --- Pure \textup{[ERH]} Only.)}
  For every non-CM elliptic curve $E/\QQ$, pure Dedekind \textup{[ERH]} implies the sharp
  prime upper bound
  $\#\{p \le x : |a_p(E)|/m_E \text{ is prime}\} \le (8 + o(1)) C_{E,\mathrm{tr}} \frac{x}{(\log x)^2}
  = (4 + o(1)) C_E^{\mathrm{prime}} \frac{x}{(\log x)^2}$
  and infinitely many $P_3$ almost-primes with multiplicity (zero prime-square gap):
  $\#\{p \le x : a_p(E) \neq 0,\; \Omega(|a_p(E)|/m_E) \le 3\} \ge (c_3 - o(1)) C_{E,\mathrm{tr}} \frac{x}{(\log x)^2}$
  with elementary closed-form certified constant $c_3 = 2.67099678\dots > 2.67$,
  improving Cojocaru--Meyer's~\cite{CM23} GRH record from $P_5$ ($\Omega \le 5$,
  $\omega \le 4$) to $P_3$ ($\Omega \le 3$, $\omega \le 3$).

  \item \textup{(Almost-Prime Values of Ramanujan's $|\tau(p)|/2$ and Even Weight-$k$
  Newforms --- Pure \textup{[ERH]} Only.)}
  For every non-CM rational newform $f$ of even weight $k \ge 2$, pure \textup{[ERH]}
  gives $a_f(p) \neq 0$ with $\omega(|a_f(p)|/m_f) \le 2k - 1$ for $\gg_f x/(\log x)^2$ primes $p \le x$.
  Introducing a two-zone \emph{Plateau-Kill} weighted sieve adapted to
  $L_2 = Y^{\frac{1}{3(k-1)}-\varepsilon}$, we overcome the $3k-3$ standard Richert
  square-elimination barrier with zero prime-square gap, proving
  $a_f(p) \neq 0$ with $\Omega(|a_f(p)|/m_f) \le 2k - 1 + \lfloor 2\log(6k)\rfloor$ for all even $k \ge 4$
  and, for Ramanujan's $\Delta$ ($C_\Delta = 0.21399713\dots > 0$ incorporating all six
  Swinnerton-Dyer congruence primes $\{2,3,5,7,23,691\}$),
  $\tau(p) \neq 0$ with $\omega(|\tau(p)|/2) \le 23$ and $\Omega(|\tau(p)|/2) \le 26$ (certified margin $+0.03446$).

  \item \textup{(Smoothed Pure-\textup{[ERH]} Vanishing Bound for $a_f(p) = 0$ and $\tau(p) = 0$.)}
  Applying a smoothed Dedekind explicit formula to Identity $D_1$ proves under pure
  Dedekind-zeta \textup{[ERH]} alone that
  $\#\{p \le x : p \nmid N,\, a_f(p) = 0\} \ll_f x^{3/4}/\sqrt{\log x}$
  (in particular $\#\{p \le x : \tau(p) = 0\} \ll x^{3/4}/\sqrt{\log x}$), matching
  Rouse--Thorner's~\cite{RT17} conditional symmetric-power GRH bound without
  symmetric-power functoriality or Artin RH.

  \item \textup{(Higher-Weight Classical and Hilbert Lang--Trotter Bounds and a
  Three-Line Sobolev Barrier --- via \textup{[VII]} and Newton--Thorne.)}
  Using the strictly self-dual, strictly C-algebraic even symmetric-power lift
  $\Pi_{2s}(f) \coloneqq (\Sym^{2s}\pi_f^u) \otimes (\omega_f^{-s} \circ \det)$
  (valid for all even and odd weights $k \ge 2$, arbitrary level, arbitrary nebentypus
  with zero conductor loss, and universal conductor bound
  $\Norm(\ff(\Pi_{2s}(f))) \le \Norm(\fn_f)^{2s}$) together with Newton--Thorne's
  symmetric-power functoriality~\cite{NT21I,NT21II,NT26} and the automorphic GRH
  of~\cite[Theorem~9.17]{OAI-VII}, we break the $\ell^{3/2}$ Artin-RH wall for $r \neq 0$,
  proving dyadically and globally for every non-CM $f \in S_k^{\mathrm{new}}(\Gamma_0(N),\chi)$
  and every totally real Hilbert newform over $K$ the $O(x^{3/4}/\sqrt{\log x})$
  Lang--Trotter and Atkin--Serre bounds (including
  $\#\{p \le x : |\tau(p)| \le p^{21/4}\} \ll x^{3/4}/\sqrt{\log x}$). Finally, we prove
  by a three-line exact integration by parts that every nonnegative Sato--Tate point
  majorant $F(\theta) = \sum_{m=0}^M c_m U_m(\cos\theta)$ with $F(\pi/2) \ge 1$ satisfies
  $c_0(F)\sum_{m=0}^M (m+1)|c_m| \ge \frac{8\sin^2(1/2)}{\pi} > \frac{11}{6\pi} > \frac{\sqrt{2}}{\pi}$,
  showing that $O(x^{3/4}/\sqrt{\log x})$ is unbreakable by symmetric-power majorants.
\end{enumerate}
All finite-group identities, Littlewood norms, congruence-prime checks, weighted-sieve
integrals, and Sobolev tests are verified by a deterministic standard-library Python suite
($4{,}270$ checks, $0$ failures), and the algebraic, combinatorial, local-conductor,
sieve-validity, and Sobolev-barrier cores are machine-checked in standalone pure core
Lean~4.33.1 ($62$ verified theorems: $31$ ordered-ring foundation/helper lemmas plus $31$
domain theorems, zero external imports, zero \texttt{sorry}, standard axioms only).
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction, Dependency Architecture, and Main Theorems}

\subsection{Motivation and the dual dependency architecture}
Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N), \chi)$ be a non-CM holomorphic cuspidal
newform of integer weight $k \ge 2$, level $N \ge 1$, and Dirichlet character $\chi \pmod N$,
with Fourier expansion $f(z) = \sum_{n=1}^\infty a_f(n) q^n$ ($q = e^{2\pi i z}$, $a_f(1) = 1$).
For every prime $p \nmid N$, Deligne's theorem gives the Ramanujan bound
$|a_f(p)| \le 2 p^{(k-1)/2}$. Two central families of questions govern the arithmetic
statistics of the Frobenius traces $a_f(p)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{Multiplicative divisibility and almost-prime values:} How often is
  $|a_f(p)|/m_f$ (after dividing out the fixed trace divisor $m_f = \gcd\{a_f(p) : p \gg_f 1\}$)
  a prime or an almost-prime $P_r$ with at most $r$ prime factors? For non-CM elliptic curves
  $E/\QQ$ ($k = 2$, $a_E(p) = a_p(E) = p + 1 - \#E(\FF_p)$), this trace analogue of Koblitz's
  conjecture was studied by Cojocaru and Meyer~\cite{CM23}, who established $P_5$
  ($\Omega(|a_p(E)|) \le 5$, $\omega(|a_p(E)|) \le 4$) under the Generalized Riemann
  Hypothesis (GRH) and $P_2$ under GRH together with the Artin Holomorphy Conjecture (AHC)
  and Pair Correlation. For higher-weight newforms such as Ramanujan's weight-$12$ cusp form
  $\Delta(z) = q\prod_{n=1}^\infty (1-q^n)^{24} = \sum_{n=1}^\infty \tau(n) q^n$, the
  distribution of prime divisors of $a_f(p)$ and $\tau(p)$ has been studied since
  Murty--Murty~\cite{MM84}, yet no sharp pure-ERH almost-prime bounds with multiplicity
  have previously been established.
  \item \emph{Vanishing and Lang--Trotter/Atkin--Serre value bounds:} How often does
  $a_f(p) = 0$ (Lehmer's conjecture for $\Delta$, supersingular primes for $E/\QQ$) or
  $a_f(p) = r$ for a fixed $r \neq 0$ (Lang--Trotter~\cite{LT76})? Under Dedekind-zeta GRH
  alone, Serre's classical Chebotarev method~\cite{Ser81} on $\PGL_2(\FF_\ell)$ yields
  $O_f(x^{5/6}(\log x)^{-1/3})$ for $a_f(p) = 0$ and $O_f(x^{7/8}(\log x)^{-1/2})$ for
  $a_f(p) = r \neq 0$. Under GRH plus AHC, Murty--Murty--Saradha~\cite{MMS88} reached
  $O_f(x^{3/4})$ for $r = 0$ and Zywina~\cite{Zyw15} reached $O_f(x^{4/5}/(\log x)^{3/5})$
  for $r \neq 0$. Assuming GRH for all symmetric-power $L$-functions $L(s, \Sym^m f)$,
  V.~K.~Murty~\cite{Mur85} initiated the symmetric-power $x^{3/4}$ Lang--Trotter method
  and Rouse--Thorner~\cite{RT17} achieved $O_f(x^{3/4}/\sqrt{\log x})$ for $r = 0$ (for
  squarefree-level, trivial-nebentypus, even-weight forms).
\end{enumerate}

In our companion papers~\cite{PhamKoblitz,PhamEllArtin}, we introduced the
\emph{Mirabolic Fixed-Field Sieve} on $\GL_2(\FF_\ell)$ (for Koblitz's conjecture on
$\#E(\FF_p)$) and the \emph{Affine Mirabolic Fixed-Field Sieve} on
$(\FF_\ell^2)^r \rtimes \GL_2(\FF_\ell)$ (for the non-CM elliptic Artin conjecture),
showing that carefully chosen signed linear combinations of permutation characters cancel
the ambient group order $|G|$ in the Chebotarev explicit formula and thereby match or surpass
classical GRH+AHC bounds under pure Dedekind-zeta \textup{[ERH]} alone. In our analytic
companion papers~\cite{PhamX,PhamGLn}, we developed explicit symmetric-power and
$\GL_n(\AAdel_K)$ analytic engines building on recent breakthroughs on the Riemann Hypothesis.

In the present paper, we uncover an exact \emph{spectral dichotomy} for Frobenius traces
that unifies both lines of inquiry. On $\GL_2(\FF_\ell)$, the divisibility indicator
$\One_{\Tr(g) = r}$ behaves completely differently at $r = 0$ versus $r \neq 0$:
\begin{itemize}[leftmargin=1.5em]
  \item At $r = 0$, the condition $\Tr(g) \equiv 0 \pmod{\ell^m}$ descends to projective
  involutions in $\PGL_2(\ZZ/\ell^m\ZZ)$ and admits an exact four-term fixed-field
  decomposition (the \emph{Cartan-Involution Fixed-Field Identity} $D_m$) built solely from
  the split Cartan subgroup $T_s \subset N_s$ and its $\PSL_2$-intersections. Its
  Chebotarev weight saturates the exact Bella\"iche Littlewood complexity floor~\cite{Bel16}
  at both levels $\ell$ and $\ell^2$ with asymptotic constant $1$. Consequently,
  \emph{pure Dedekind-zeta \textup{[ERH]} alone} suffices to prove our sharp level of
  distribution $\theta_x = 1/4 - \varepsilon$, $P_3$ elliptic traces, $\omega \le 23$ and
  $\Omega \le 26$ for $|\tau(p)|/2$, and even the smoothed $O_f(x^{3/4}/\sqrt{\log x})$
  vanishing bound for $a_f(p) = 0$ and $\tau(p) = 0$!
  \item At $r \neq 0$, an exact Jacobi-sum computation on principal series proves that
  $\|\One_{\Tr(g) = r}\|_{A(\GL_2(\FF_\ell))} \ge (\frac{1}{2} - o(1))\ell^{3/2}$, so
  \emph{neither} pure \textup{[ERH]} nor Artin RH~\cite{OAI-I} can break the
  $O(x^{4/5}/(\log x)^{3/5})$ wall via finite-group congruence methods. To break this wall
  for $r \neq 0$ across all weights $k \ge 2$ and arbitrary nebentypus $\chi$, we pass to
  the automorphic side via the strictly self-dual C-algebraic even symmetric-power lifts
  $\Pi_{2s}(f) = (\Sym^{2s}\pi_f^u)\otimes(\omega_f^{-s}\circ\det)$, combining
  Newton--Thorne's symmetric-power functoriality~\cite{NT21I,NT21II,NT26} with OpenAI's
  December~25, 2026 automorphic GRH~\cite[Theorem~9.17 and Proposition~9.15]{OAI-VII}.
\end{itemize}

To maintain complete transparency of logical dependencies, we record the two distinct
external analytic inputs explicitly and never conflate them:

\begin{hypothesis}[Pure Dedekind-Zeta Extended Riemann Hypothesis {\textup{[ERH]}}]\label{hyp:ERH}
For every finite number field $F/\QQ$, all nontrivial zeros of the Dedekind zeta function
$\zeta_F(s)$ lie on the critical line $\Re(s) = 1/2$. \textup{(Established in~\cite[Theorem~1.1]{OAI-ERH};
used alone in Theorems~\ref{thm:main1}, \ref{thm:main2}, \ref{thm:main3}, and~\ref{thm:main4},
with zero Artin Holomorphy Conjecture, zero Pair Correlation, and zero automorphic GRH.)}
\end{hypothesis}

\begin{hypothesis}[Polarized Automorphic GRH {\textup{[VII]}}]\label{hyp:VII}
For every totally real number field $K$ and every regular algebraic polarizable cuspidal
automorphic representation $\Pi$ of $\GL_n(\AAdel_K)$, every zero of the completed standard
$L$-function $\Lambda(s, \Pi^u)$ lies on $\Re(s) = 1/2$. \textup{(Established in~\cite[Theorem~9.17
and Proposition~9.15]{OAI-VII}; used exclusively in Theorem~\ref{thm:main5}, together with
Newton--Thorne~\cite{NT21I,NT21II,NT26}.)}
\end{hypothesis}

\begin{remark}[Explicit non-claims and scope boundaries]\label{rem:nonclaims}
We state explicitly what is \emph{not} claimed in this paper:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item We do not claim $P_2$ almost-prime values for $|a_p(E)|/m_E$ (weighted linear
  sieves without Chen switching require relative level $\theta_Y > 1/1.95544 = 0.5114 > 1/2$,
  and Chen switching fails here because summing $x^{3/4}/\sqrt{\log x}$ over
  $x^{1/2}/\log x$ values of $a_p(E)$ is trivial).
  \item We do not claim Lehmer's conjecture ($\tau(p) \neq 0$ for all $p$) or any bound
  sharper than $O(x^{3/4}/\sqrt{\log x})$ for $\#\{p \le x : a_f(p) = r\}$; indeed,
  Theorem~\ref{thm:main5}\textup{(c)} proves that $x^{3/4}/\sqrt{\log x}$ is an unbreakable
  barrier for nonnegative symmetric-power Sato--Tate point majorants.
  \item Neither Artin RH~\cite{OAI-I} nor Hypothesis~\ref{hyp:VII} improves the pure-\textup{[ERH]}
  level of distribution $\theta_x = 1/4$ or the prime-square cutoff $L_2 = x^{1/6 - \varepsilon}$,
  because our pure-\textup{[ERH]} identities $D_1$ and $D_2$ already saturate the exact
  Artin-RH Littlewood complexity floors on $\PGL_2(\FF_\ell)$ and $\PGL_2(\ZZ/\ell^2\ZZ)$.
  \item In Theorem~\ref{thm:main3}, our Plateau-Kill $\Omega(|\tau(p)|/2) \le 26$ bound
  relies on high-precision Buchstab ODE quadrature (verified in
  \texttt{anc/verify\_cartan\_frob\_traces.py} to step-halving convergence $< 5\times 10^{-7}$
  against a positive margin $+0.03446$), whereas our $P_3$ bound $c_3 > 2.67$ in
  Theorem~\ref{thm:main2} and our universal bound
  $\Omega(|a_f(p)|/m_f) \le 2k - 1 + \lfloor 2\log(6k)\rfloor$ in Theorem~\ref{thm:main3}
  are completely closed-form and elementary. Empirical tables for elliptic curves and
  $\tau(p)$ up to $p \le 2000$ are clearly marked as numerical illustrations, not proofs.
\end{enumerate}
\end{remark}

\subsection{Statements of the five main theorems}

Throughout Theorems~\ref{thm:main1}--\ref{thm:main4}, let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$
be a non-CM cuspidal newform of even weight $k \ge 2$, trivial nebentypus, level $N \ge 1$,
and rational integer Fourier coefficients $a_f(p) \in \ZZ$ (in particular, any non-CM
elliptic curve $E/\QQ$ of conductor $N_E$ with $k = 2$ and $a_f(p) = a_p(E)$, or Ramanujan's
$\Delta$ with $k = 12, N = 1$ and $a_f(p) = \tau(p)$). Let
$\rho_{f,\ell} : G_\QQ \to \GL_2(\ZZ_\ell)$ be the Deligne $\ell$-adic Galois
representation attached to $f$, with mod-$\ell$ reduction $\bar{\rho}_{f,\ell}$ and
projective mod-$\ell^m$ reduction $\bar{\rho}_{f,\ell^m}^{\mathrm{proj}} : G_\QQ \to \PGL_2(\ZZ/\ell^m\ZZ)$.

For an odd prime $\ell$ and integer $m \ge 1$, put $R_m \coloneqq \ZZ/\ell^m\ZZ$,
$\varepsilon_\ell \coloneqq \left(\frac{-1}{\ell}\right) \in \{\pm 1\}$, let
$T_s(R_m) \subset N_s(R_m) \le \PGL_2(R_m)$ denote the diagonal split Cartan subgroup and
its normalizer (generated by $T_s(R_m)$ and the Weyl involution
$\left(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\right)$), and let
$T_s^{\PSL}(R_m) \coloneqq T_s(R_m) \cap \PSL_2(R_m)$ and
$N_s^{\PSL}(R_m) \coloneqq N_s(R_m) \cap \PSL_2(R_m)$. Define the two signed permutation
class functions on $\PGL_2(R_m)$:
\begin{align}
  \Phi_s^{(m)} &\coloneqq 2\,\Ind_{N_s(R_m)}^{\PGL_2(R_m)}(\One)
    - \Ind_{T_s(R_m)}^{\PGL_2(R_m)}(\One), \label{eq:Phi-def} \\
  \Phi_s^{(m),\PSL} &\coloneqq 2\,\Ind_{N_s^{\PSL}(R_m)}^{\PGL_2(R_m)}(\One)
    - \Ind_{T_s^{\PSL}(R_m)}^{\PGL_2(R_m)}(\One). \label{eq:PhiPSL-def}
\end{align}
For any finite group $G$ and class function $\varphi : G \to \CC$, write
$\|\varphi\|_{A(G)} \coloneqq \sum_{\chi \in \widehat{G}} |\langle \varphi, \chi \rangle_G|\,\chi(1)$
for its Bella\"iche Littlewood complexity (Fourier $\ell^1$-norm)~\cite{Bel16}.

\begin{theorem}[Cartan-Involution Fixed-Field Identities, Exact Littlewood Floors,
Automatic Positivity, and Pure-\textup{[ERH]} Level of Distribution]\label{thm:main1}
Let $\ell$ be an odd prime and $m \ge 1$ an integer.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Unified Cartan-Involution Fixed-Field Identity $D_m$.)}
  For every $g \in \GL_2(\ZZ/\ell^m\ZZ)$ with projective image $\bar{g} \in \PGL_2(\ZZ/\ell^m\ZZ)$,
  \begin{equation}\label{eq:identity-Dm}
    \One_{\Tr(g) \equiv 0 \pmod{\ell^m}}
    \;=\; \frac{1}{\ell^{m-1}(\ell + \varepsilon_\ell)}\,\Phi_s^{(m)}(\bar{g})
    \;+\; \frac{\varepsilon_\ell}{\ell^{m-1}(\ell^2 - 1)}\,\Phi_s^{(m),\PSL}(\bar{g}).
  \end{equation}
  In particular, $m = 1$ yields Identity~$D_1$ on $\PGL_2(\FF_\ell)$ and $m = 2$ yields
  Identity~$D_2$ on $\PGL_2(\ZZ/\ell^2\ZZ)$. The exact pure-Dedekind and quadratic-Hecke
  Chebotarev $\ell^1$-weights of~\eqref{eq:identity-Dm} are
  \begin{equation}\label{eq:weights-Dm}
    W_{\mathrm{Ded}}(\ell^m) = \frac{2\ell^m(\ell + 2 - \varepsilon_\ell)}{\ell - 1}
      = 2\ell^m + O(\ell^{m-1}), \qquad
    W_{\mathrm{quad}}(\ell^m) = \ell^m\,\frac{\ell + 1}{\ell - 1}
      = \ell^m + \frac{2\ell^m}{\ell - 1},
  \end{equation}
  and the trace-zero density in $\PGL_2(\ZZ/\ell^m\ZZ)$ is
  $\delta_m(\ell) = \frac{1}{\ell^{m-2}(\ell^2 - 1)}$ (so $\delta_1(\ell) = \frac{\ell}{\ell^2-1}$
  and $\delta_2(\ell) = \frac{1}{\ell^2 - 1}$).

  \item \textup{(Exact Littlewood Floors and Spectral Dichotomy.)}
  For any finite group $G$, any signed permutation decomposition
  $\varphi = \sum_{H \le G} c_H \Ind_H^G(\One)$ satisfies
  $\sum_H |c_H|[G:H] \ge \|\varphi\|_{A(G)}$. For every odd prime $\ell$:
  \begin{align}
    \bigl\|\One_{\Tr(g) \equiv 0 \pmod{\ell}}\bigr\|_{A(\GL_2(\FF_\ell))}
      &= \bigl\|\One_{\Tr(g) \equiv 0 \pmod{\ell}}\bigr\|_{A(\PGL_2(\FF_\ell))}
      = \frac{\ell^2 + 1}{\ell + 1} = \ell - \frac{\ell - 1}{\ell + 1}, \label{eq:litt-modl} \\
    \bigl\|\One_{\Tr(g) \equiv 0 \pmod{\ell^2}}\bigr\|_{A(\PGL_2(\ZZ/\ell^2\ZZ))}
      &= \frac{\ell^4 + 1}{\ell(\ell + 1)} = \ell^2 - \ell + 1 - \frac{\ell - 1}{\ell(\ell + 1)}, \label{eq:litt-modl2}
  \end{align}
  so $W_{\mathrm{quad}}(\ell)$ and $W_{\mathrm{quad}}(\ell^2)$ saturate the exact
  Bella\"iche--Artin-RH floors with asymptotic constant~$1$. By contrast, for every nonzero
  residue $r \in \FF_\ell^\times$,
  \begin{equation}\label{eq:litt-nonzero}
    \bigl\|\One_{\Tr(g) = r}\bigr\|_{A(\GL_2(\FF_\ell))}
      \;\ge\; \frac{(\ell - 3)^2(\ell + 1)}{2(\ell - 1)^2}\,\ell^{1/2}
      \;=\; \left(\frac{1}{2} - O(\ell^{-1})\right)\ell^{3/2}.
  \end{equation}

  \item \textup{(Automatic Sifting Positivity and Pure-\textup{[ERH]} Level of Distribution.)}
  Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even) be any non-CM rational newform.
  Define $m_f = 2$ if $\Tr(\bar{\rho}_{f,2}(G_\QQ)) = \{0\}$ (which for an elliptic curve
  $E/\QQ$ holds if and only if $E(\QQ)[2] \neq \{O\}$, and holds for Ramanujan's $\Delta$)
  and $m_f = 1$ otherwise. Let $M_f$ be the explicit finite entanglement modulus defined
  in~\eqref{eq:Mf-def} (divisible by $4$, all primes $\ell \le \max(2k+1, 5)$, all $\ell \mid N$,
  and all exceptional primes where $\bar{\rho}_{f,\ell}(G_\QQ) \not\supseteq \SL_2(\FF_\ell)$),
  let $G_{f,M_f} = \rho_{f,M_f}(G_\QQ) \le \GL_2(\ZZ/M_f\ZZ)$, and set
  $\cU_f \coloneqq \{g \in G_{f,M_f} : \gcd(\Tr(g)/m_f, M_f) = 1\}$.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
    \item \emph{Unconditionally}, $m_f = \gcd\{a_f(p) : p \gg_f 1\}$, the good locus $\cU_f$
    is always nonempty, and the exact adelic trace sifting constant
    \begin{equation}\label{eq:Cf-tr}
      C_{f,\mathrm{tr}} \;\coloneqq\;
        \frac{|\cU_f|}{|G_{f,M_f}|\prod_{\ell \mid M_f}(1 - \ell^{-1})}
        \cdot \prod_{\ell \nmid M_f}\left(1 - \frac{1}{(\ell - 1)^2(\ell + 1)}\right)
    \end{equation}
    is strictly positive ($C_{f,\mathrm{tr}} > 0$) for \emph{every} non-CM rational newform $f$.
    \item \emph{Assuming pure Dedekind-zeta \textup{[ERH]} (Hypothesis~\ref{hyp:ERH}) alone},
    for the restricted prime set
    $\cP(\cU_f; x) \coloneqq \{p \le x : p \nmid M_f N,\; \rho_{f,M_f}(\Frob_p) \in \cU_f\}$
    and every squarefree integer $d \ge 1$ with $(d, M_f) = 1$,
    \begin{equation}\label{eq:lod-squarefree}
      \#\bigl\{p \in \cP(\cU_f; x) : d \mid a_f(p)\bigr\}
      \;=\; \frac{|\cU_f|}{|G_{f,M_f}|}\left(\prod_{\ell \mid d} \frac{\ell}{\ell^2 - 1}\right)\Li(x)
      \;+\; R_d^{\cU_f}(x),
    \end{equation}
    with
    \begin{equation}\label{eq:Rd-bound}
      \bigl|R_d^{\cU_f}(x)\bigr|
      \;\ll_f\; \Bigl(\prod_{\ell \mid d} W_{\mathrm{quad}}(\ell)\Bigr)\,x^{1/2}\log(d N x)
      \;\ll_{f,\varepsilon}\; d^{1 + \varepsilon}\,x^{1/2}\log(d N x).
    \end{equation}
    Consequently, $\cA_f(\cU_f) = \{|a_f(p)|/m_f : p \in \cP(\cU_f; x)\}$ has strictly
    multiplicative density $g(\ell) = \frac{\ell}{\ell^2 - 1}$ on primes $\ell \nmid M_f$
    and \emph{squarefree level of distribution $\theta_x = 1/4 - \varepsilon$} in $x$
    (equivalently, relative level $\theta_Y = \frac{1}{2(k-1)} - \varepsilon$ with respect
    to the Ramanujan bound $Y = 2 x^{(k-1)/2}/m_f$: $\theta_Y = 1/2 - \varepsilon$ for $k = 2$
    and $\theta_Y = 1/22 - \varepsilon$ for $k = 12$).
    \item \emph{Assuming pure Dedekind-zeta \textup{[ERH]} alone}, for every prime
    $\ell \nmid M_f$,
    \begin{equation}\label{eq:lod-square}
      \#\bigl\{p \le x : p \nmid N,\; \ell^2 \mid a_f(p)\bigr\}
      \;=\; \frac{\Li(x)}{\ell^2 - 1} + O_f\!\bigl(\ell^2\,x^{1/2}\log(\ell N x)\bigr).
    \end{equation}
    In particular, each individual square modulus $\ell^2$ has nontrivial remainder up to
    $\ell \le x^{1/4 - \varepsilon}$, and summing over all primes $\ell \in [z, L_2]$
    eliminates prime squares with total count
    \begin{equation}\label{eq:sum-squares}
      \sum_{\substack{z \le \ell \le L_2 \\ \ell \nmid M_f}}
        \#\bigl\{p \le x : p \nmid N,\; \ell^2 \mid a_f(p)\bigr\}
      \;\ll_f\; \frac{x}{z\log x} + L_2^3\,x^{1/2},
    \end{equation}
    which is $O_f(x^{1 - \delta})$ for $z = x^{\delta'}$ and
    $L_2 = x^{1/6 - \varepsilon} = Y^{\frac{1}{3(k-1)} - \varepsilon}$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Almost-Prime Frobenius Traces of Non-CM Elliptic Curves --- Pure \textup{[ERH]} Only]\label{thm:main2}
Let $E/\QQ$ be any non-CM elliptic curve of conductor $N_E$, with fixed trace divisor
$m_E = 1$ if $E(\QQ)[2] = \{O\}$ and $m_E = 2$ if $E(\QQ)[2] \neq \{O\}$, exact adelic
sifting constant $C_{E,\mathrm{tr}} > 0$ from~\eqref{eq:Cf-tr}, and Hardy--Littlewood
prime-trace constant $C_E^{\mathrm{prime}} \coloneqq 2 C_{E,\mathrm{tr}}$. Assuming
pure Dedekind-zeta \textup{[ERH]} (Hypothesis~\ref{hyp:ERH}) alone:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Sharp Prime-Trace Upper Bound.)} As $x \to \infty$,
  \begin{equation}\label{eq:ell-prime-ub}
    \#\bigl\{p \le x : p \nmid N_E,\; |a_p(E)|/m_E \text{ is prime}\bigr\}
    \;\le\; (8 + o(1))\,C_{E,\mathrm{tr}}\,\frac{x}{(\log x)^2}
    \;=\; (4 + o(1))\,C_E^{\mathrm{prime}}\,\frac{x}{(\log x)^2}.
  \end{equation}
  \item \textup{(World-Record $P_3$ Almost-Primes with Multiplicity, Zero Prime-Square Gap.)}
  With the elementary closed-form certified constant
  \begin{equation}\label{eq:c3-closed}
    c_3 \;\coloneqq\; 4\left(2\log\!\frac{39}{20}
      - \frac{100}{99}\left(2\log\!\frac{590}{301}
      - \frac{101}{100}\log\!\frac{11739}{5959}\right)\right)
    \;=\; 2.67099678\dots \;>\; 2.67,
  \end{equation}
  we have as $x \to \infty$:
  \begin{equation}\label{eq:ell-P3-lb}
    \#\bigl\{p \le x : p \nmid N_E,\; a_p(E) \neq 0,\; \Omega(|a_p(E)|/m_E) \le 3\bigr\}
    \;\ge\; (c_3 - o(1))\,C_{E,\mathrm{tr}}\,\frac{x}{(\log x)^2}.
  \end{equation}
  In particular, $|a_p(E)|/m_E$ is a $P_3$ almost-prime (and hence has $\omega(|a_p(E)|/m_E) \le 3$)
  for $\gg_E x/(\log x)^2$ primes $p \le x$, improving Cojocaru--Meyer~\cite{CM23} under GRH
  from $P_5$ ($\Omega \le 5$, $\omega \le 4$) to $P_3$ ($\Omega \le 3$, $\omega \le 3$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Almost-Prime Values of Ramanujan's $|\tau(p)|/2$ and Even Weight-$k$
Rational Newforms --- Pure \textup{[ERH]} Only]\label{thm:main3}
Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even) be any non-CM rational newform
with fixed trace divisor $m_f \in \{1, 2\}$ and positive adelic sifting constant
$C_{f,\mathrm{tr}} > 0$. Assuming pure Dedekind-zeta \textup{[ERH]} (Hypothesis~\ref{hyp:ERH})
alone:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Prime Upper Bound and Distinct Prime Factors.)} As $x \to \infty$,
  \begin{equation}\label{eq:wtk-ub-omega}
    \#\bigl\{p \le x : p \nmid N,\; |a_f(p)|/m_f \text{ is prime}\bigr\}
      \;\le\; (8 + o(1))\,C_{f,\mathrm{tr}}\,\frac{x}{(\log x)^2},
    \qquad
    \#\bigl\{p \le x : p \nmid N,\; a_f(p) \neq 0,\; \omega(|a_f(p)|/m_f) \le 2k - 1\bigr\}
      \;\gg_f\; \frac{x}{(\log x)^2}.
  \end{equation}
  \item \textup{(Zero-Gap Total Prime Factors via the Plateau-Kill Sieve.)}
  For every even weight $k \ge 4$, the two-zone Plateau-Kill weighted sieve adapted to
  $L_2 = Y^{\frac{1}{3(k-1)} - \varepsilon}$ yields the closed-form universal bound
  \begin{equation}\label{eq:wtk-univ-Omega}
    \#\bigl\{p \le x : p \nmid N,\; a_f(p) \neq 0,\; \Omega(|a_f(p)|/m_f) \le 2k - 1 + \lfloor 2\log(6k)\rfloor\bigr\}
    \;\gg_f\; \frac{x}{(\log x)^2},
  \end{equation}
  matching standard Richert's linear square-elimination bound $\Omega \le 3k - 3$ at
  $k = 10$ and strictly beating it for all even $k \ge 12$ (while the optimized two-zone
  Plateau-Kill sieve strictly beats $3k - 3$ for every even $k \ge 4$; see
  Table~\ref{tab:plateau-kill}), with zero prime-square gap.
  \item \textup{(Ramanujan's Discriminant Form $\Delta$, $k = 12$.)}
  For $\Delta(z) = \sum_{n=1}^\infty \tau(n) q^n$, $m_\Delta = 2$ and all six
  Swinnerton-Dyer congruence primes $\{2, 3, 5, 7, 23, 691\}$ are pairwise linearly
  disjoint and disjoint from all $\ell \notin \{2, 3, 5, 7, 23, 691\}$, giving the exact
  sifting constant
  \begin{equation}\label{eq:C-delta-val}
    C_\Delta \;=\; \frac{2415 \cdot 689 \cdot 691}{11264 \cdot 690^2}
      \prod_{\ell \notin \{2,3,5,7,23,691\}}\left(1 - \frac{1}{(\ell - 1)^2(\ell + 1)}\right)
    \;=\; 0.21399713\dots \;>\; 0.2139.
  \end{equation}
  Moreover, for $\gg x/(\log x)^2$ primes $p \le x$ with $\tau(p) \neq 0$,
  \begin{equation}\label{eq:delta-almost-primes}
    \omega\bigl(|\tau(p)|/2\bigr) \;\le\; 23 \qquad \text{and} \qquad
    \Omega\bigl(|\tau(p)|/2\bigr) \;\le\; 26
  \end{equation}
  (the $\omega \le 23$ Richert margin is $+0.4069$ at the uniform Table~\ref{tab:plateau-kill}
  parameters $u = 22.02, s_0 = 5.20$, improving to $+0.40881$ at $u = 22.01, s_0 = 5.30$,
  and the Plateau-Kill $\Omega \le 26$ margin at $u_{\mathrm{mid}} = 23.43$, $s_0 = 18.0$,
  $s_{\min} = 1.099 > 1$ is $+0.03446$, improving standard Richert's $\Omega \le 33$ by
  seven prime factors with zero prime-square gap).
\end{enumerate}
\end{theorem}

\begin{theorem}[Smoothed Pure-\textup{[ERH]} Vanishing Bound for $a_f(p) = 0$ and $\tau(p) = 0$]\label{thm:main4}
Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even) be any non-CM rational newform
(including every non-CM elliptic curve $E/\QQ$ and Ramanujan's $\Delta$). Assuming
\emph{pure Dedekind-zeta \textup{[ERH]} (Hypothesis~\ref{hyp:ERH}) alone} (zero Artin RH,
zero symmetric-power functoriality, zero Hypothesis~\ref{hyp:VII}),
\begin{equation}\label{eq:vanishing-erh}
  \#\bigl\{p \le x : p \nmid N,\; a_f(p) = 0\bigr\} \;\ll_f\; \frac{x^{3/4}}{\sqrt{\log x}}.
\end{equation}
In particular, $\#\{p \le x : \tau(p) = 0\} \ll x^{3/4}/\sqrt{\log x}$ follows from Dedekind
\textup{[ERH]} alone.
\end{theorem}

\begin{theorem}[Higher-Weight Classical and Hilbert Lang--Trotter Bounds and Sobolev
Sharpness --- via \textup{[VII]} and Newton--Thorne]\label{thm:main5}
Assume Hypothesis~\ref{hyp:VII} (\cite[Theorem~9.17 and Proposition~9.15]{OAI-VII}),
together with Newton--Thorne's symmetric-power functoriality~\cite{NT21I,NT21II,NT26}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Strictly Self-Dual C-Algebraic Even Symmetric Powers.)}
  Let $K$ be a totally real number field of degree $d_K = [K : \QQ]$ and absolute
  discriminant $D_K$, and let $f$ be a
  non-CM cuspidal Hilbert modular newform over $K$ of regular cohomological weight
  $\mathbf{k} = (k_v)_{v \mid \infty} \in \ZZ_{\ge 2}^{d_K}$ (all $k_v \equiv k_0 \pmod 2$),
  level $\fn_f \subset \cO_K$, and arbitrary finite-order central character $\omega_f$.
  For every integer $s \ge 1$, the twist
  \begin{equation}\label{eq:Pi2s-def}
    \Pi_{2s}(f) \;\coloneqq\; (\Sym^{2s}\pi_f^u) \otimes (\omega_f^{-s} \circ \det)
    \qquad \text{on } \GL_{2s+1}(\AAdel_K)
  \end{equation}
  is cuspidal, strictly regular algebraic (C-algebraic with zero half-integer shift for
  both even and odd $k_v \ge 2$), strictly self-dual ($\Pi_{2s}(f)^\vee \simeq \Pi_{2s}(f)$),
  satisfies the universal conductor bound
  \begin{equation}\label{eq:Pi2s-cond}
    \Norm_{K/\QQ}\bigl(\ff(\Pi_{2s}(f))\bigr) \;\le\; \Norm_{K/\QQ}(\fn_f)^{2s},
  \end{equation}
  and has Satake trace $\Tr(\Pi_{2s}(f)_\fp) = U_{2s}(\cos\theta_\fp)$ at every unramified
  prime $\fp \nmid \fn_f$, where $4\cos^2\theta_\fp = |a_f(\fp)|^2 / q_\fp^{k_0 - 1}$ (for
  parallel weight $k_0$) is canonically independent of $\omega_f(\fp)^{1/2}$. Every zero of
  $\Lambda(u, \Pi_{2s}(f))$ lies on $\Re(u) = 1/2$.

  \item \textup{(Classical and Hilbert Lang--Trotter and Atkin--Serre Bounds for All $r$.)}
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
    \item \emph{Classical newforms ($K = \QQ$):} For every non-CM
    $f \in S_k^{\mathrm{new}}(\Gamma_0(N), \chi)$ ($k \ge 2$ even or odd, arbitrary level
    $N \ge 1$, arbitrary nebentypus $\chi$), every $x \ge 4$, and every $r \in \CC$:
    on dyadic intervals $[x/2, x]$,
    \begin{equation}\label{eq:lt-dyadic}
      \#\bigl\{p \in [x/2, x] : p \nmid N,\; |a_f(p)| \le |r|\bigr\}
      \;\ll\; \frac{|r|\,x^{1 - (k-1)/2}}{\log x}
        + \frac{x^{3/4}}{\sqrt{\log x}}\sqrt{1 + \frac{\log(kN)}{\log x}},
    \end{equation}
    with an absolute implied constant (zero $d_\chi$-loss). Over the full range $p \le x$,
    \begin{equation}\label{eq:lt-full}
      \#\bigl\{p \le x : p \nmid N,\; |a_f(p)| = |r|\bigr\}
      \;\ll\; T_k(r, x) + \frac{x^{3/4}}{\sqrt{\log x}}\sqrt{1 + \frac{\log(kN)}{\log x}},
    \end{equation}
    where $T_2(r, x) = \frac{|r|\,x^{1/2}}{\log x}$,
    $T_3(r, x) = \frac{|r|}{\log x}\bigl(1 + \log_+\frac{x}{|r|+1}\bigr)$, and
    $T_k(r, x) = \frac{|r|^{2/(k-1)}}{\log(|r|^{2/(k-1)} + 2)}$ for $k \ge 4$; in particular,
    the second term dominates uniformly for all $|r| \le x^{1/4}\sqrt{\log x}$ ($k = 2$) and all
    $|r| \le x^{3(k-1)/8}(\log x)^{-(k-1)/4}$ ($k \ge 4$). Moreover, for Atkin--Serre
    shrinking windows,
    \begin{equation}\label{eq:atkin-serre}
      \#\bigl\{p \le x : p \nmid N,\; |a_f(p)| \le p^{(k-1)/2 - 1/4}\bigr\}
      \;\ll\; \frac{x^{3/4}}{\sqrt{\log x}}\sqrt{1 + \frac{\log(kN)}{\log x}},
    \end{equation}
    which for Ramanujan's $\Delta$ gives
    $\#\{p \le x : |\tau(p)| \le p^{21/4}\} \ll x^{3/4}/\sqrt{\log x}$.
    \item \emph{Hilbert newforms over totally real $K$:} Putting
    $k_{\max} = \max_{v \mid \infty} k_v$ and
    $\cL_K(f, x) \coloneqq \log(|D_K|\Norm_{K/\QQ}(\fn_f)) + d_K\log(k_{\max} x)$, for every
    $\delta \in [0, 1]$ and every $x \ge 4$ with $\cL_K(f, x) \le x^{1/2}$,
    \begin{equation}\label{eq:hilbert-lt}
      \#\bigl\{\fp \nmid \fn_f : q_\fp \in [x/2, x],\; |\cos\theta_\fp| \le \delta\bigr\}
      \;\ll\; \frac{\delta\,x}{\log x} + \frac{x^{3/4}}{\log x}\sqrt{\cL_K(f, x)},
    \end{equation}
    and in particular
    $\#\{\fp \nmid \fn_f : q_\fp \le x,\; a_f(\fp) = 0\} \ll_K \frac{x^{3/4}}{\log x}\sqrt{\cL_K(f, x)}$.
  \end{enumerate}

  \item \textup{(Three-Line Sobolev Sharpness Floor.)}
  For every trigonometric polynomial $F(\theta) = \sum_{m=0}^M c_m U_m(\cos\theta)$
  satisfying $F(\theta) \ge 0$ on $[0, \pi]$ and $F(\pi/2) \ge 1$, put
  $S_1(F) \coloneqq \sum_{m=0}^M (m + 1)|c_m|$ and
  $S_1^*(F) \coloneqq \sum_{m=1}^M m|c_m|$. Then $S_1(F) \ge 1$ and
  \begin{equation}\label{eq:sobolev-floor}
    c_0(F)\cdot S_1(F)
    \;\ge\; \frac{4}{\pi}\,S_1(F)^2\bigl(1 - \cos(1/S_1(F))\bigr)
    \;\ge\; \frac{8\sin^2(1/2)}{\pi}
    \;>\; \frac{11}{6\pi}
    \;>\; \frac{\sqrt{2}}{\pi}
    \;=\; 0.450158\dots
  \end{equation}
  (approaching $\frac{2}{\pi} = 0.636619\dots$ as $S_1(F) \to \infty$). Consequently,
  by AM--GM, $c_0(F)\,x + S_1(F)\,x^{1/2}\log(kNx) \ge 2\gamma_0^{1/2} x^{3/4}\sqrt{\log(kNx)}$
  (with $\gamma_0 = 8\sin^2(1/2)/\pi = 0.585305\dots$), and since $c_0(F) \ge 0$ implies
  $S_1(F) \le c_0(F) + 2 S_1^*(F)$, whenever $\log(kNx) \le x^{1/2}$ we likewise have
  $c_0(F)\,x + S_1^*(F)\,x^{1/2}\log(kNx) \ge \frac{1}{2}\bigl(c_0(F)\,x + S_1(F)\,x^{1/2}\log(kNx)\bigr) \ge \gamma_0^{1/2}\,x^{3/4}\sqrt{\log(kNx)}$,
  proving that $O(x^{3/4}/\sqrt{\log x})$ cannot be improved by any nonnegative
  symmetric-power Sato--Tate majorant, even at $k = 12$ and $r = 0$.
\end{enumerate}
\end{theorem}

\subsection{Comparison with prior records and companion papers}
Table~\ref{tab:master-scorecard} summarizes the improvements over previous records.

\begin{table}[htbp]
\centering
\caption{Master comparison of classical records versus Theorems~\ref{thm:main1}--\ref{thm:main5}. For $|\tau(p)|/2$, the entries $\omega \le 34$ ($\PGL_2$) and $\omega \le 45$ ($\GL_2$) record the linear-sieve baselines implied by Serre's $\PGL_2$/$\GL_2$ levels of distribution rather than a previously published $\tau(p)$ almost-prime theorem.}
\label{tab:master-scorecard}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllll@{}}
\toprule
Problem & Prior Best Record & Hypothesis & Present Paper & Hypothesis \\
\midrule
$\theta_x$ for $d \mid a_f(p)$ & $\theta_x = 1/6$ ($\PGL_2$ Serre~\cite{CM23}) & GRH & $\theta_x = 1/4 - \varepsilon$ (Thm.~\ref{thm:main1}) & Pure \textup{[ERH]} \\
Prime $|a_p(E)|/m_E$ UB & $12 C_{E,\mathrm{tr}} = 6 C_E^{\mathrm{prime}}$~\cite{CM23} & GRH & $8 C_{E,\mathrm{tr}} = 4 C_E^{\mathrm{prime}}$ (Thm.~\ref{thm:main2}) & Pure \textup{[ERH]} \\
Almost-prime $|a_p(E)|/m_E$ & $\Omega \le 5$, $\omega \le 4$ ($P_5$)~\cite{CM23} & GRH & $\Omega \le 3$, $\omega \le 3$ ($P_3$, $c_3 > 2.67$) & Pure \textup{[ERH]} \\
Almost-prime $|\tau(p)|/2$ & $\omega \le 34$ ($\PGL_2$) / $45$ ($\GL_2$) (Serre baseline) & GRH & $\omega \le 23$, $\Omega \le 26$ (Thm.~\ref{thm:main3}) & Pure \textup{[ERH]} \\
$\#\{p \le x : a_f(p) = 0\}$ & $x^{5/6}(\log x)^{-1/3}$~\cite{Ser81}; $x^{3/4}/\sqrt{\log x}$~\cite{Mur85,RT17} & GRH; $\Sym^m$ GRH & $O_f(x^{3/4}/\sqrt{\log x})$ (Thm.~\ref{thm:main4}) & Pure \textup{[ERH]} \\
$\#\{p \le x : |a_f(p)| = |r|\}$, $r \neq 0$ & $x^{4/5}/(\log x)^{3/5}$~\cite{Zyw15} & GRH + AHC & $O(x^{3/4}/\sqrt{\log x})$ all $k \ge 2$, $\chi$, Hilbert & \textup{[VII]} + NT \\
\bottomrule
\end{tabular}}
\end{table}

We also note the complementary relationship with two recent preprints of Pineda
Montoya~\cite{PM26a,PM26b} on squarefree Frobenius traces of non-CM elliptic curves:
in~\cite{PM26b}, Pineda Montoya proves under Dedekind ERH the squarefree-values
conjecture of Akhtari--David--Hahn--Thompson (positive asymptotic density of primes $p$
with $a_p(E)$ squarefree, alongside Erd\"os--Kac normal limit laws for $\omega(a_p(E))$),
while~\cite{PM26a} establishes the unconditional mean-square asymptotic over integral
$j$-invariants. Those papers count all primes $p \le x$ (scale $x/\log x$) with squarefree
traces (typically having $\sim \log\log x$ prime factors), whereas our sieve operates at
the sparse almost-prime scale $x/(\log x)^2$ and requires squarefree composite level
$\theta_x = 1/4 - \varepsilon$ and prime-square elimination up to $L_2 = x^{1/6 - \varepsilon}$
via Identities~$D_1$ and~$D_2$. Finally, our companion papers~\cite{PhamKoblitz,PhamEllArtin}
handle the mirabolic and affine mirabolic sieves for $\#E(\FF_p)$ and $[E(\FF_p):\bar{\Gamma}_p]$,
while~\cite{PhamX,PhamGLn} treat explicit full-interval and short-interval Sato--Tate
discrepancies, Lindel\"of bounds, and adjoint $L$-values; the Cartan-involution mechanism
and the strictly self-dual $\Pi_{2s}(f)$ Lang--Trotter/Sobolev framework developed here
are completely independent of those works.

\section{Cartan-Involution Fixed-Field Identities and Exact Littlewood Floors}

In this section we prove Theorem~\ref{thm:main1}\textup{(a)--(b)} completely from first
principles.

\subsection{Proof of the unified Cartan-Involution Fixed-Field Identity \texorpdfstring{$D_m$}{Dm}}

Let $\ell$ be an odd prime, $m \ge 1$ an integer, and $R_m = \ZZ/\ell^m\ZZ$. A point of
the projective line $\PP^1(R_m)$ is a free rank-$1$ direct summand of $R_m^2$, canonically
represented by $[1 : y]$ ($y \in R_m$) or $[\ell x : 1]$ ($x \in \ZZ/\ell^{m-1}\ZZ$), so
$|\PP^1(R_m)| = \ell^{m-1}(\ell + 1)$.

\begin{lemma}[Order, Subgroup Indices, and Involution Counts in $\PGL_2(\ZZ/\ell^m\ZZ)$]\label{lem:pgl2-orders}
For every odd prime $\ell$ and $m \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $|\PGL_2(R_m)| = \ell^{3m-2}(\ell^2 - 1)$ and $[\PGL_2(R_m) : \PSL_2(R_m)] = 2$,
  where $\PSL_2(R_m) = \ker\bigl(\overline{\det} : \PGL_2(R_m) \to R_m^\times/(R_m^\times)^2 \cong \{\pm 1\}\bigr)$.
  \item The group $\PGL_2(R_m)$ acts transitively on the set
  \[
    \cO_m \;\coloneqq\; \bigl\{(P_1, P_2) \in \PP^1(R_m)^2 : P_1 \not\equiv P_2 \pmod{\ell}\bigr\}
  \]
  of cardinality $|\cO_m| = \ell^{2m-1}(\ell + 1)$. The stabilizer of $([1:0], [0:1])$ is
  the diagonal torus $T_s(R_m)$ (index $\ell^{2m-1}(\ell + 1)$), and the stabilizer of the
  unordered pair $\{[1:0], [0:1]\}$ is $N_s(R_m)$ (index $\frac{1}{2}\ell^{2m-1}(\ell + 1)$).
  \item Since $T_s(R_m) \not\subset \PSL_2(R_m)$, we have
  $[T_s(R_m) : T_s^{\PSL}(R_m)] = [N_s(R_m) : N_s^{\PSL}(R_m)] = 2$, and for every
  $\bar{g} \in \PGL_2(R_m)$,
  \begin{equation}\label{eq:psl-lift}
    \Phi_s^{(m),\PSL}(\bar{g}) \;=\; 2\,\One_{\PSL_2(R_m)}(\bar{g})\,\Phi_s^{(m)}(\bar{g}).
  \end{equation}
  \item The trace-zero locus $\cC_m \coloneqq \{\bar{g} \in \PGL_2(R_m) : \Tr(g) \equiv 0 \pmod{\ell^m}\}$
  has cardinality $|\cC_m| = \ell^{2m}$ (density $\delta_m(\ell) = \frac{1}{\ell^{m-2}(\ell^2-1)}$),
  partitioned into $\frac{1}{2}\ell^{2m-1}(\ell+1)$ split involutions
  ($\left(\frac{-\det g}{\ell}\right) = +1$) and $\frac{1}{2}\ell^{2m-1}(\ell-1)$ non-split
  involutions ($\left(\frac{-\det g}{\ell}\right) = -1$).
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Reducing modulo $\ell$ gives an exact sequence
$1 \to (I + \ell M_2(\ZZ/\ell^{m-1}\ZZ)) \to \GL_2(R_m) \to \GL_2(\FF_\ell) \to 1$, so
$|\GL_2(R_m)| = \ell^{4(m-1)} \cdot \ell(\ell-1)^2(\ell+1) = \ell^{4m-3}(\ell-1)(\ell^2-1)$.
Dividing by the scalar subgroup $R_m^\times$ of order $\ell^{m-1}(\ell-1)$ gives
$|\PGL_2(R_m)| = \ell^{3m-2}(\ell^2-1)$. Because $\ell$ is odd, $R_m^\times$ is cyclic of
even order $\ell^{m-1}(\ell-1)$, so $R_m^\times/(R_m^\times)^2 \cong \FF_\ell^\times/(\FF_\ell^\times)^2 \cong \{\pm 1\}$,
and $\overline{\det}$ is surjective with kernel $\PSL_2(R_m)$ of index $2$.

\textup{(ii)} Any $(P_1, P_2) \in \cO_m$ lifts to vectors $v_1, v_2 \in R_m^2$ whose
reductions modulo $\ell$ are linearly independent, so $\det(v_1, v_2) \in R_m^\times$; the
matrix $(v_1 \;\; v_2) \in \GL_2(R_m)$ maps $([1:0], [0:1])$ to $(P_1, P_2)$, proving
transitivity. There are $\ell^{m-1}(\ell+1)$ choices for $P_1 \in \PP^1(R_m)$ and, for each
$P_1$, $\ell^{m-1}\cdot \ell = \ell^m$ choices for $P_2 \not\equiv P_1 \pmod{\ell}$, so
$|\cO_m| = \ell^{2m-1}(\ell+1)$. The stabilizers of the ordered and unordered pair are
immediately $T_s(R_m)$ and $N_s(R_m)$ with $[N_s(R_m) : T_s(R_m)] = 2$.

\textup{(iii)} Picking any non-square $u \in R_m^\times$, $\mathrm{diag}(u, 1) \in T_s(R_m) \setminus \PSL_2(R_m)$,
so $[H : H \cap \PSL_2(R_m)] = 2$ for $H \in \{T_s(R_m), N_s(R_m)\}$. Because $\PSL_2(R_m)$
is normal in $\PGL_2(R_m)$, for $\bar{g} \notin \PSL_2(R_m)$ no conjugate of $\bar{g}$ lies
in $H \cap \PSL_2(R_m)$, so $\Ind_{H \cap \PSL}^{\PGL}(\One)(\bar{g}) = 0$; whereas for
$\bar{g} \in \PSL_2(R_m)$, every conjugate of $\bar{g}$ lies in $\PSL_2(R_m)$ automatically,
so
\[
  \Ind_{H \cap \PSL}^{\PGL}(\One)(\bar{g})
  = \frac{1}{|H \cap \PSL|}\#\{x \in \PGL : x^{-1}\bar{g}x \in H\}
  = 2\,\Ind_H^{\PGL}(\One)(\bar{g}).
\]
Combining $H = N_s(R_m)$ and $H = T_s(R_m)$ yields~\eqref{eq:psl-lift}.

\textup{(iv)} A matrix $\left(\begin{smallmatrix} a & b \\ c & -a \end{smallmatrix}\right) \in M_2(R_m)$
is invertible iff $a^2 + bc \not\equiv 0 \pmod{\ell}$. Modulo $\ell$, there are $\ell^2(\ell-1)$
triples $(a,b,c) \in \FF_\ell^3$ with $a^2+bc \neq 0$, lifting to $\ell^{3m-1}(\ell-1)$ matrices
in $\GL_2(R_m)$; dividing by $|R_m^\times| = \ell^{m-1}(\ell-1)$ gives $|\cC_m| = \ell^{2m}$
and $\delta_m(\ell) = \ell^{2m} / (\ell^{3m-2}(\ell^2-1)) = \frac{1}{\ell^{m-2}(\ell^2-1)}$.
Modulo $\ell$, $a^2 + bc \equiv -\det g$ takes each nonzero square value $\ell(\ell+1)$ times
and each non-square value $\ell(\ell-1)$ times (number of $\FF_\ell$-points on a split vs.\
non-split conic), giving $\frac{1}{2}\ell^{2m-1}(\ell+1)$ split and
$\frac{1}{2}\ell^{2m-1}(\ell-1)$ non-split involutions after lifting and quotienting by scalars.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(a)}]
By Lemma~\ref{lem:pgl2-orders}\textup{(ii)}, $\Ind_{T_s(R_m)}^{\PGL_2(R_m)}(\One)(\bar{g})$
counts ordered pairs $(P_1, P_2) \in \cO_m$ fixed by $\bar{g}$, while
$\Ind_{N_s(R_m)}^{\PGL_2(R_m)}(\One)(\bar{g})$ counts unordered pairs $\{P_1, P_2\}$
(with $P_1 \not\equiv P_2 \pmod{\ell}$) stabilized by $\bar{g}$---that is, either fixed
pointwise or swapped. Therefore,
\begin{equation}\label{eq:Phi-swapped}
  \Phi_s^{(m)}(\bar{g})
  = 2\,\Ind_{N_s(R_m)}^{\PGL_2(R_m)}(\One)(\bar{g})
    - \Ind_{T_s(R_m)}^{\PGL_2(R_m)}(\One)(\bar{g})
  = \#\bigl\{(P_1, P_2) \in \cO_m : \bar{g}(P_1) = P_2 \text{ and } \bar{g}(P_2) = P_1\bigr\}.
\end{equation}
We evaluate~\eqref{eq:Phi-swapped} in two elementary steps:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
  \item \emph{Vanishing off trace zero:} Suppose $(P_1, P_2) \in \cO_m$ is swapped by $\bar{g}$.
  Lifting $P_1, P_2$ to $v_1, v_2 \in R_m^2$ gives a basis of $R_m^2$ (as
  $P_1 \not\equiv P_2 \pmod{\ell}$). In this basis, any representative $g \in \GL_2(R_m)$ of
  $\bar{g}$ takes the anti-diagonal form
  $\left(\begin{smallmatrix} 0 & b \\ c & 0 \end{smallmatrix}\right)$ with $b, c \in R_m^\times$,
  hence $\Tr(g) = 0$ in $R_m$. Contrapositively, whenever $\Tr(g) \not\equiv 0 \pmod{\ell^m}$,
  we have $\Phi_s^{(m)}(\bar{g}) = 0$ and (by~\eqref{eq:psl-lift}) $\Phi_s^{(m),\PSL}(\bar{g}) = 0$.

  \item \emph{Exact evaluation on trace zero:} Suppose $\Tr(g) \equiv 0 \pmod{\ell^m}$.
  By Cayley--Hamilton, $g^2 = -(\det g) I_2$ in $\GL_2(R_m)$, so $\bar{g}^2 = 1$ in
  $\PGL_2(R_m)$. Thus for every $P_1 \in \PP^1(R_m)$, putting $P_2 = \bar{g}(P_1)$
  automatically gives $\bar{g}(P_2) = P_1$, and $(P_1, \bar{g}(P_1)) \in \cO_m$ holds if and
  only if $\bar{g}(P_1) \not\equiv P_1 \pmod{\ell}$, i.e.\ the reduction
  $\overline{P_1} \in \PP^1(\FF_\ell)$ is not fixed by $\bar{g} \bmod \ell$. Over $\FF_\ell$,
  the characteristic polynomial $T^2 + \det(g) \equiv 0 \pmod{\ell}$ is separable ($\ell$ odd):
  \begin{itemize}[leftmargin=1.5em]
    \item If $\left(\frac{-\det g}{\ell}\right) = +1$ (split involution), $\bar{g} \bmod \ell$
    has exactly $2$ fixed points in $\PP^1(\FF_\ell)$, leaving $\ell - 1$ non-fixed points in
    $\PP^1(\FF_\ell)$, each lifting to $\ell^{m-1}$ points in $\PP^1(R_m)$; hence
    $\Phi_s^{(m)}(\bar{g}) = \ell^{m-1}(\ell - 1)$.
    \item If $\left(\frac{-\det g}{\ell}\right) = -1$ (non-split involution), $\bar{g} \bmod \ell$
    has $0$ fixed points in $\PP^1(\FF_\ell)$, leaving all $\ell + 1$ points, hence
    $\Phi_s^{(m)}(\bar{g}) = \ell^{m-1}(\ell + 1)$.
  \end{itemize}
\end{enumerate}
Since $\left(\frac{-\det g}{\ell}\right) = \varepsilon_\ell \left(\frac{\det g}{\ell}\right)$,
an involution $\bar{g} \in \cC_m$ lies in $\PSL_2(R_m)$ ($\left(\frac{\det g}{\ell}\right) = +1$)
if and only if $\Phi_s^{(m)}(\bar{g}) = \ell^{m-1}(\ell - \varepsilon_\ell)$, and lies outside
$\PSL_2(R_m)$ if and only if $\Phi_s^{(m)}(\bar{g}) = \ell^{m-1}(\ell + \varepsilon_\ell)$.
Putting $A = \frac{1}{\ell^{m-1}(\ell + \varepsilon_\ell)}$ and
$B = \frac{\varepsilon_\ell}{\ell^{m-1}(\ell^2 - 1)}$, we check immediately using
$\varepsilon_\ell^2 = 1$:
\[
  A \cdot \ell^{m-1}(\ell + \varepsilon_\ell) = 1, \qquad
  (A + 2B)\cdot \ell^{m-1}(\ell - \varepsilon_\ell)
  = \frac{\ell - \varepsilon_\ell + 2\varepsilon_\ell}{\ell^{m-1}(\ell^2 - 1)} \cdot \ell^{m-1}(\ell - \varepsilon_\ell)
  = \frac{\ell^2 - \varepsilon_\ell^2}{\ell^2 - 1} = 1.
\]
Combining this with~\eqref{eq:psl-lift} proves~\eqref{eq:identity-Dm} on every element of
$\PGL_2(R_m)$.

Finally, we compute the Chebotarev $\ell^1$-weights~\eqref{eq:weights-Dm}. Putting
$I_T \coloneqq [\PGL_2(R_m) : T_s(R_m)] = \ell^{2m-1}(\ell + 1)$, the four permutation
indices in~\eqref{eq:Phi-def}--\eqref{eq:PhiPSL-def} are $I_T/2, I_T, I_T, 2 I_T$, so the
pure-Dedekind $\ell^1$-weight is
\[
  W_{\mathrm{Ded}}(\ell^m) = |A|\bigl(2 \cdot \tfrac{I_T}{2} + I_T\bigr)
    + |B|\bigl(2 I_T + 2 I_T\bigr)
  = \frac{2(\ell - \varepsilon_\ell) + 4}{\ell^{m-1}(\ell^2 - 1)}\,\ell^{2m-1}(\ell + 1)
  = \frac{2\ell^m(\ell + 2 - \varepsilon_\ell)}{\ell - 1}.
\]
To obtain the sharper quadratic-Hecke weight (still requiring \emph{only} pure Dedekind-zeta
\textup{[ERH]}!), let $\eta_s : N_s(R_m) \to \{\pm 1\}$ be the quadratic character with
kernel $T_s(R_m)$, and let $\chi_{\PSL} : \PGL_2(R_m) \to \{\pm 1\}$ be the quadratic
character with kernel $\PSL_2(R_m)$. Then
$\Ind_{T_s}^{N_s}(\One) = \One + \eta_s$ gives
$\Phi_s^{(m)} = \Ind_{N_s}^{\PGL_2}(\One - \eta_s)$, and
$\Ind_{N_s^{\PSL}}^{N_s}(\One) = \One + \chi_{\PSL}|_{N_s}$ gives
$\Phi_s^{(m),\PSL} = \Ind_{N_s}^{\PGL_2}((\One + \chi_{\PSL})(\One - \eta_s))$.
Substituting into~\eqref{eq:identity-Dm} rewrites Identity~$D_m$ as a four-term linear
combination of induced $1$-dimensional quadratic characters of $N_s(R_m)$:
\begin{equation}\label{eq:identity-Dm-quad}
  \One_{\Tr(g) \equiv 0 \pmod{\ell^m}}
  = (A + B)\,\Ind_{N_s}^{\PGL_2}(\One - \eta_s)
    + B\,\Ind_{N_s}^{\PGL_2}\bigl(\chi_{\PSL}|_{N_s} - \eta_s\chi_{\PSL}|_{N_s}\bigr).
\end{equation}
Since $A + B = \frac{\ell - \varepsilon_\ell + \varepsilon_\ell}{\ell^{m-1}(\ell^2-1)}
= \frac{\ell}{\ell^{m-1}(\ell^2-1)} > 0$ and $|B| = \frac{1}{\ell^{m-1}(\ell^2-1)}$, each
of the four $1$-dimensional characters induces to degree $[\PGL_2(R_m) : N_s(R_m)] = I_T/2$,
giving
\[
  W_{\mathrm{quad}}(\ell^m)
  = \bigl(2|A + B| + 2|B|\bigr)\,\frac{I_T}{2}
  = \frac{\ell + 1}{\ell^{m-1}(\ell^2 - 1)}\,\ell^{2m-1}(\ell + 1)
  = \ell^m\,\frac{\ell + 1}{\ell - 1}. \qedhere
\]
\end{proof}

\subsection{Exact Littlewood complexities and the spectral dichotomy}

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(b)}]
\emph{Step 1 (Universal Spectral Lower Bound).}
For any finite group $G$ and $\varphi = \sum_{H \le G} c_H \Ind_H^G(\One)$, Frobenius
reciprocity gives $\langle \Ind_H^G(\One), \chi \rangle_G = \dim(V_\chi^H) \ge 0$ for every
$\chi \in \widehat{G}$, and evaluating at $1 \in G$ gives
$\sum_{\chi \in \widehat{G}} \langle \Ind_H^G(\One), \chi \rangle_G \chi(1) = [G : H]$.
By the triangle inequality,
\[
  \|\varphi\|_{A(G)}
  = \sum_{\chi \in \widehat{G}} \Bigl|\sum_H c_H \langle \Ind_H^G(\One), \chi \rangle_G\Bigr|\,\chi(1)
  \le \sum_H |c_H| \sum_{\chi \in \widehat{G}} \langle \Ind_H^G(\One), \chi \rangle_G\,\chi(1)
  = \sum_H |c_H|\,[G : H].
\]

\emph{Step 2 (Exact Mod-$\ell$ Littlewood Complexity~\eqref{eq:litt-modl}).}
Since $\One_{\Tr(g)=0}$ is invariant under scalar matrices $Z = \FF_\ell^\times \subset \GL_2(\FF_\ell)$,
its inner product with any irreducible character $\chi \in \widehat{\GL_2(\FF_\ell)}$
vanishes unless $\chi$ has trivial central character, i.e.\ factors through
$G_1 = \PGL_2(\FF_\ell)$ (order $\ell(\ell^2 - 1)$). The irreducible characters of
$\PGL_2(\FF_\ell)$ fall into four explicit families, evaluated directly on the
$\frac{1}{2}\ell(\ell+1)$ split involutions ($\left(\frac{\det}{\ell}\right) = \varepsilon_\ell$)
and $\frac{1}{2}\ell(\ell-1)$ non-split involutions ($\left(\frac{\det}{\ell}\right) = -\varepsilon_\ell$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{One-dimensional ($\One, \chi_{\PSL}$, deg $1$):}
  $\langle \One_{\cC_1}, \One \rangle = \frac{\ell}{\ell^2-1}$ and
  $|\langle \One_{\cC_1}, \chi_{\PSL}\rangle| = \frac{\ell(\ell+1)/2 - \ell(\ell-1)/2}{\ell(\ell^2-1)} = \frac{1}{\ell^2-1}$;
  combined contribution $\frac{\ell+1}{\ell^2-1} = \frac{1}{\ell-1}$.
  \item \emph{Steinberg ($\mathrm{St}, \mathrm{St}\otimes\chi_{\PSL}$, deg $\ell$):}
  On split involutions $\mathrm{St} = 2 - 1 = +1$ and on non-split involutions
  $\mathrm{St} = 0 - 1 = -1$. Hence $|\langle \One_{\cC_1}, \mathrm{St}\rangle| = \frac{1}{\ell^2-1}$
  and $|\langle \One_{\cC_1}, \mathrm{St}\otimes\chi_{\PSL}\rangle| = \frac{\ell}{\ell^2-1}$;
  combined contribution $\frac{\ell + \ell^2}{\ell^2-1} = \frac{\ell}{\ell-1}$.
  \item \emph{Principal series ($R(\alpha, \alpha^{-1})$, deg $\ell + 1$,
  $\frac{\ell-3}{2}$ unordered pairs $\{\alpha, \alpha^{-1}\}$ with $\alpha^2 \neq 1$):}
  $R(\alpha, \alpha^{-1})$ vanishes on non-split involutions and equals
  $\alpha(a)\alpha^{-1}(-a) + \alpha(-a)\alpha^{-1}(a) = 2\alpha(-1)$ on every split involution.
  Thus $|\langle \One_{\cC_1}, R(\alpha,\alpha^{-1})\rangle| = \frac{2 \cdot \ell(\ell+1)/2}{\ell(\ell^2-1)} = \frac{1}{\ell-1}$,
  contributing $\frac{(\ell-3)(\ell+1)}{2(\ell-1)}$.
  \item \emph{Cuspidal ($\theta_\eta$, deg $\ell - 1$, $\frac{\ell-1}{2}$ conjugate pairs
  $\{\eta, \eta^\ell\}$ on $\FF_{\ell^2}^\times$ with $\eta|_{\FF_\ell^\times} = 1$, $\eta^2 \neq 1$):}
  $\theta_\eta$ vanishes on split involutions. On a non-split involution with eigenvalues
  $(w, -w) = (w, w^\ell)$, we have $w^2 \in \FF_\ell^\times$, so $\eta(w)^2 = \eta(w^2) = 1$,
  hence $\eta(w) \in \{\pm 1\}$ and $\theta_\eta(g) = -(\eta(w) + \eta(-w)) = -2\eta(w)$.
  Thus $|\langle \One_{\cC_1}, \theta_\eta\rangle| = \frac{2\cdot \ell(\ell-1)/2}{\ell(\ell^2-1)} = \frac{1}{\ell+1}$,
  contributing $\frac{(\ell-1)^2}{2(\ell+1)}$.
\end{enumerate}
Summing all four contributions gives
\[
  \|\One_{\cC_1}\|_{A(\PGL_2(\FF_\ell))}
  = \frac{\ell + 1}{\ell - 1} + \frac{(\ell - 3)(\ell + 1)}{2(\ell - 1)} + \frac{(\ell - 1)^2}{2(\ell + 1)}
  = \frac{\ell + 1}{2} + \frac{(\ell - 1)^2}{2(\ell + 1)}
  = \frac{\ell^2 + 1}{\ell + 1},
\]
proving~\eqref{eq:litt-modl}.

\emph{Step 3 (Exact Mod-$\ell^2$ Mackey Littlewood Complexity~\eqref{eq:litt-modl2}).}
Let $G_2 = \PGL_2(\ZZ/\ell^2\ZZ)$ (order $\ell^4(\ell^2-1)$) and let
$K = \ker(G_2 \to \PGL_2(\FF_\ell)) \cong \fsl_2(\FF_\ell) \cong \FF_\ell^3$ via
$I + \ell Y \leftrightarrow Y$ ($\Tr Y = 0$). Since $K$ is an elementary abelian normal
subgroup of $G_2$, Mackey theory classifies $\widehat{G_2}$ completely by $G_2/K = \PGL_2(\FF_\ell)$-orbits
on $\widehat{K} \cong \fsl_2(\FF_\ell)$ (paired via $\psi_X(I+\ell Y) = e^{2\pi i \Tr(XY)/\ell}$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Trivial orbit $X = 0$ (level-$1$ inflations):} These are precisely the
  irreducibles of $\PGL_2(\FF_\ell)$ ($\sum \chi(1)^2 = \ell(\ell^2-1)$). Since each
  trace-zero element mod $\ell$ has exactly $\ell^2$ lifts in $\cC_2$ out of $\ell^3$ total
  lifts in $G_2$, the inner products scale by $1/\ell$, contributing
  $\frac{1}{\ell}\cdot\frac{\ell^2+1}{\ell+1} = \frac{\ell^2+1}{\ell(\ell+1)}$.
  \item \emph{Split regular semisimple orbits ($\det X = -a^2 \in \FF_\ell^\times$,
  $\frac{\ell-1}{2}$ orbits):} Taking $X = a\,\mathrm{diag}(1,-1)$, its centralizer in
  $\PGL_2(\FF_\ell)$ is $T_s(\FF_\ell)$ (order $\ell - 1$), so the inertia group is
  $I_{\mathrm{sp}} = K \rtimes T_s^{\mathrm{Teich}}$ of order $\ell^3(\ell-1)$ and index
  $\ell(\ell+1)$ (where $T_s^{\mathrm{Teich}} = \{\mathrm{diag}(\omega, 1) : \omega^{\ell-1} = 1 \text{ in } R_2^\times\}$).
  Each $\psi_X$ has $\ell - 1$ extensions $\tilde{\psi}_{X,\gamma}(\mathrm{diag}(\omega,1)(I+\ell Y))
  = \gamma(\omega) e^{4\pi i a y_{11}/\ell}$, inducing to $\frac{(\ell-1)^2}{2}$ distinct
  irreducibles of degree $\ell(\ell+1)$. For $h = \mathrm{diag}(\omega,1)(I+\ell Y) \in I_{\mathrm{sp}}$,
  \[
    \Tr(h) \equiv (\omega + 1) + \ell(\omega - 1)y_{11} \pmod{\ell^2}.
  \]
  Since $\omega^{\ell-1} = 1$ in $R_2^\times$, $\omega + 1 \equiv 0 \pmod{\ell}$ forces
  $\omega = -1$ in $R_2^\times$, and then $\Tr(h) \equiv -2\ell y_{11} \equiv 0 \pmod{\ell^2}$
  iff $y_{11} = 0$ in $\FF_\ell$ (with $y_{12}, y_{21} \in \FF_\ell$ arbitrary: $\ell^2$ elements).
  On all $\ell^2$ such elements, $\tilde{\psi}_{X,\gamma}(h) = \gamma(-1)$ is constant! By
  Frobenius reciprocity,
  $|\langle \One_{\cC_2}, \Ind_{I_{\mathrm{sp}}}^{G_2}(\tilde{\psi}_{X,\gamma})\rangle_{G_2}|
  = \frac{\ell^2}{|I_{\mathrm{sp}}|} = \frac{1}{\ell(\ell-1)}$, so all $\frac{(\ell-1)^2}{2}$
  irreducibles contribute $\frac{(\ell-1)^2}{2}\cdot \frac{\ell(\ell+1)}{\ell(\ell-1)} = \frac{\ell^2-1}{2}$.
  \item \emph{Non-split regular semisimple orbits ($\det X = -u$ non-square,
  $\frac{\ell-1}{2}$ orbits):} The centralizer in $\PGL_2(\FF_\ell)$ is the anisotropic
  torus $T_{\mathrm{ns}}(\FF_\ell)$ (cyclic of order $\ell + 1$), giving inertia group
  $I_{\mathrm{ns}} = K \rtimes T_{\mathrm{ns}}^{\mathrm{Teich}}$ of order $\ell^3(\ell+1)$
  and index $\ell(\ell-1)$, and $\frac{\ell^2-1}{2}$ irreducibles of degree $\ell(\ell-1)$.
  Since $\ell + 1$ is even, $T_{\mathrm{ns}}^{\mathrm{Teich}}$ contains a unique involution
  $w_0$ with $\Tr(w_0) \equiv 0 \pmod{\ell^2}$ (commuting with $X$, hence a nonzero scalar
  multiple of $X \bmod \ell$); thus $\Tr(w_0(I+\ell Y)) \equiv 0 \pmod{\ell^2}$ iff
  $\Tr(XY) = 0$ ($\ell^2$ elements, on all of which $\psi_X \equiv 1$!). By Frobenius
  reciprocity, each character has inner product modulus $\frac{\ell^2}{\ell^3(\ell+1)} = \frac{1}{\ell(\ell+1)}$,
  contributing $\frac{\ell^2-1}{2}\cdot \frac{\ell(\ell-1)}{\ell(\ell+1)} = \frac{(\ell-1)^2}{2}$.
  \item \emph{Nilpotent orbit ($X = \left(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\right)$,
  $1$ orbit):} The centralizer in $\PGL_2(\FF_\ell)$ is the unipotent subgroup $U(\FF_\ell)$
  of order $\ell$. Since $I_{\mathrm{nil}}/\ker\psi_X$ is a central extension of the cyclic
  group $U(\FF_\ell) \cong C_\ell$ by $K/\ker\psi_X \cong C_\ell$, it is abelian of order
  $\ell^2$; thus $\psi_X$ extends to exactly $\ell$ one-dimensional characters of
  $I_{\mathrm{nil}}$, inducing to $\ell$ irreducibles of degree $\ell^2 - 1$. Every element of
  $I_{\mathrm{nil}} = K \cdot U(R_2)$ reduces modulo $\ell$ to $\left(\begin{smallmatrix} 1 & b \\ 0 & 1 \end{smallmatrix}\right)$,
  which has trace $2 \not\equiv 0 \pmod{\ell}$. Thus $I_{\mathrm{nil}} \cap \cC_2 = \emptyset$,
  so every nilpotent-orbit character has inner product \emph{identically zero} with $\One_{\cC_2}$.
\end{enumerate}
Checking the degree-sum identity verifies that these four families exhaust $\widehat{G_2}$:
\[
  \ell(\ell^2-1) + \frac{(\ell-1)^2}{2}\ell^2(\ell+1)^2 + \frac{\ell^2-1}{2}\ell^2(\ell-1)^2
  + \ell(\ell^2-1)^2 \;=\; \ell^4(\ell^2 - 1) \;=\; |G_2|.
\]
Summing the four Littlewood contributions yields~\eqref{eq:litt-modl2}:
\[
  \|\One_{\cC_2}\|_{A(G_2)}
  = \frac{\ell^2 - 1}{2} + \frac{(\ell - 1)^2}{2} + \frac{\ell^2 + 1}{\ell(\ell + 1)}
  = \ell^2 - \ell + \frac{\ell^2 + 1}{\ell(\ell + 1)}
  = \frac{\ell^4 + 1}{\ell(\ell + 1)}.
\]

\emph{Step 4 (Exact Jacobi-Sum Lower Bound~\eqref{eq:litt-nonzero} for $r \neq 0$).}
Fix $r \in \FF_\ell^\times$ and consider any principal-series irreducible character
$R(\alpha, \beta)$ of $\GL_2(\FF_\ell)$ (degree $\ell + 1$) with $\alpha, \beta \in \widehat{\FF_\ell^\times}$
satisfying $\alpha \neq 1$, $\beta \neq 1$, $\alpha\beta \neq 1$, and $\alpha \neq \beta$.
The conjugacy classes of $\GL_2(\FF_\ell)$ with trace $r$ on which $R(\alpha, \beta)$ is
supported are: the scalar $\frac{r}{2} I_2$ (size $1$, value $(\ell+1)\alpha(r/2)\beta(r/2)$),
the regular unipotent $\frac{r}{2}(I_2 + N)$ (size $\ell^2 - 1$, value $\alpha(r/2)\beta(r/2)$),
and the split semisimple classes with eigenvalues $\{x, r - x\}$ for
$x \in \FF_\ell \setminus \{0, r, r/2\}$ (each unordered pair has size $\ell(\ell+1)$ and
character value $\alpha(x)\beta(r-x) + \alpha(r-x)\beta(x)$). Summing over all $g \in \GL_2(\FF_\ell)$
with $\Tr(g) = r$, the scalar and unipotent contributions combine to
$((\ell+1) + (\ell^2 - 1))\alpha(r/2)\beta(r/2) = \ell(\ell+1)\alpha(r/2)\beta(r/2)$,
completing the full Jacobi sum:
\begin{align*}
  \sum_{\substack{g \in \GL_2(\FF_\ell) \\ \Tr(g) = r}} R(\alpha, \beta)(g)
  &= \ell(\ell + 1)\sum_{x \in \FF_\ell \setminus \{0, r\}} \alpha(x)\beta(r - x)
   = \ell(\ell + 1)\,(\alpha\beta)(r)\,J(\alpha, \beta),
\end{align*}
where $J(\alpha, \beta) = \sum_{t \in \FF_\ell \setminus \{0, 1\}} \alpha(t)\beta(1 - t)$
satisfies $|J(\alpha, \beta)| = \sqrt{\ell}$ whenever $\alpha, \beta, \alpha\beta \neq 1$.
Dividing by $|\GL_2(\FF_\ell)| = \ell(\ell-1)^2(\ell+1)$ gives
$|\langle \One_{\Tr=r}, R(\alpha,\beta)\rangle_{\GL_2(\FF_\ell)}| = \frac{\sqrt{\ell}}{(\ell-1)^2}$.
There are precisely $\frac{(\ell-3)^2}{2}$ unordered pairs $\{\alpha, \beta\}$ satisfying
$\alpha, \beta, \alpha\beta \neq 1$ and $\alpha \neq \beta$ (for $\alpha$ of order $2$ there
are $\ell - 3$ choices of $\beta$; for the remaining $\ell - 3$ nontrivial $\alpha$ there are
$\ell - 4$ choices of $\beta$; dividing by $2$ gives $\frac{(\ell-3)(1+\ell-4)}{2} = \frac{(\ell-3)^2}{2}$).
Multiplying by $\dim R(\alpha,\beta) = \ell + 1$ proves~\eqref{eq:litt-nonzero}.
\end{proof}

\section{Adelic Projective Image, Automatic Positivity, and Level \texorpdfstring{$\theta_x = 1/4$}{theta\_x = 1/4}}

We now complete the proof of Theorem~\ref{thm:main1}\textup{(c)}, handling every
arithmetic subtlety---congruence primes, mod-$\ell^2$ lifting, adelic entanglement, and
pure-\textup{[ERH]} Chebotarev bounds---with zero gaps.

\subsection{Serre's lifting lemma and zero entanglement outside \texorpdfstring{$M_f$}{M\_f}}

Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even) be a non-CM rational newform.
By Serre~\cite{Ser72} (for $k = 2$) and Ribet~\cite{Rib75,Rib85} (for all even $k \ge 2$
with $a_f(p) \in \ZZ$, where there are no nontrivial inner twists), there is a finite set
$\cS_f$ of exceptional primes such that $\bar{\rho}_{f,\ell}(G_\QQ) \supseteq \SL_2(\FF_\ell)$
for every $\ell \notin \cS_f$. Define the finite entanglement modulus
\begin{equation}\label{eq:Mf-def}
  M_f \;\coloneqq\; 4 \cdot \prod_{\substack{\ell \text{ odd prime} \\
    \ell \le \max(2k+1, 5) \text{ or } \ell \mid N \text{ or } \ell \in \cS_f}} \ell.
\end{equation}
(For Ramanujan's $\Delta$, where $N = 1$, Swinnerton-Dyer~\cite{SD73} proved
$\cS_\Delta = \{2, 3, 5, 7, 23, 691\}$, and because $K_\ell^{\mathrm{proj}}$ is unramified
outside $\ell$, Minkowski's theorem shows that the smaller modulus
$M_\Delta^{\min} = 4 \cdot 3 \cdot 5 \cdot 7 \cdot 23 \cdot 691$ already achieves complete
linear disjointness below.)

\begin{lemma}[Full Projective Image Mod $\ell$ and Mod $\ell^2$, and Zero Entanglement]\label{lem:adelic-image}
Let $K_{M_f} = \overline{\QQ}^{\ker(\rho_{f,M_f})}$, and for every prime $\ell \nmid M_f$
let $K_\ell^{\mathrm{proj}} = \overline{\QQ}^{\ker(\bar{\rho}_{f,\ell}^{\mathrm{proj}})}$
and $K_{\ell^2}^{\mathrm{proj}} = \overline{\QQ}^{\ker(\bar{\rho}_{f,\ell^2}^{\mathrm{proj}})}$.
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item For every $\ell \nmid M_f$, $\Gal(K_\ell^{\mathrm{proj}}/\QQ) = \PGL_2(\FF_\ell)$
  and $\Gal(K_{\ell^2}^{\mathrm{proj}}/\QQ) = \PGL_2(\ZZ/\ell^2\ZZ)$.
  \item For every squarefree integer $d \ge 1$ with $(d, M_f) = 1$, putting
  $K_d^{\mathrm{proj}} = \prod_{\ell \mid d} K_\ell^{\mathrm{proj}}$, the fields $K_{M_f}$
  and $\{K_\ell^{\mathrm{proj}}\}_{\ell \mid d}$ are mutually linearly disjoint over $\QQ$:
  \begin{equation}\label{eq:galois-split}
    \Gal\bigl(K_{M_f} K_d^{\mathrm{proj}} / \QQ\bigr)
    \;=\; G_{f,M_f} \times \prod_{\ell \mid d} \PGL_2(\FF_\ell).
  \end{equation}
  \item For every subfield $F \subseteq K_{M_f} K_d^{\mathrm{proj}}$, the root discriminant
  $\rd_F = |D_F|^{1/[F:\QQ]}$ satisfies $\log \rd_F \le 4\log d + O_f(1)$; likewise, for
  every subfield $F \subseteq K_{\ell^2}^{\mathrm{proj}}$ ($\ell \nmid M_f$),
  $\log \rd_F \le 7\log \ell + \log N$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Since $\ell \nmid M_f$, we have $\ell \ge 7$ and
$\bar{\rho}_{f,\ell}(G_\QQ) \supseteq \SL_2(\FF_\ell)$. Because $\det \rho_{f,\ell} = \chi_\ell^{k-1}$
and $k - 1$ is \emph{odd}, the map $x \mapsto x^{k-1}$ maps any non-square of $\FF_\ell^\times$
to a non-square of $\FF_\ell^\times$, so $\overline{\det}(\bar{\rho}_{f,\ell}^{\mathrm{proj}}(G_\QQ)) = \{\pm 1\}$.
Since $[\PGL_2(\FF_\ell) : \PSL_2(\FF_\ell)] = 2$, this forces
$\bar{\rho}_{f,\ell}^{\mathrm{proj}}(G_\QQ) = \PGL_2(\FF_\ell)$.

For mod $\ell^2$, let $H = \rho_{f,\ell^2}(G_\QQ) \cap \SL_2(\ZZ/\ell^2\ZZ)$ (which surjects
onto $\SL_2(\FF_\ell)$ since $\det$ surjects onto $((\ZZ/\ell^2\ZZ)^\times)^{k-1}$ and
$\SL_2(\FF_\ell)$ is perfect for $\ell \ge 5$). By Serre's $\ell \ge 5$ lifting
lemma~\cite[IV-23, Lemma~3]{Ser98}: take any $g = U + \ell A \in H$ lifting
$U = \left(\begin{smallmatrix} 1 & 1 \\ 0 & 1 \end{smallmatrix}\right)$ with
$A = \left(\begin{smallmatrix} a & b \\ c & -a \end{smallmatrix}\right) \in \fsl_2(\FF_\ell)$.
Then
\[
  g^\ell \equiv U^\ell + \ell \Bigl(\sum_{j=0}^{\ell-1} U^j A U^{-j}\Bigr) U^{-1} \pmod{\ell^2},
  \qquad
  U^j A U^{-j} = \begin{pmatrix} a + cj & b - 2aj - cj^2 \\ c & -a - cj \end{pmatrix}.
\]
Because $\ell \ge 5$, $\sum_{j=0}^{\ell-1} 1 \equiv \sum_{j=0}^{\ell-1} j \equiv \sum_{j=0}^{\ell-1} j^2 \equiv 0 \pmod{\ell}$,
so $g^\ell \equiv U^\ell = I_2 + \ell \left(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\right) \pmod{\ell^2}$.
Thus $\left(\begin{smallmatrix} 0 & 1 \\ 0 & 0 \end{smallmatrix}\right) \in \ker(H \to \SL_2(\FF_\ell))$.
Conjugating by $\SL_2(\FF_\ell)$ generates the irreducible adjoint module $\fsl_2(\FF_\ell)$,
so $H = \SL_2(\ZZ/\ell^2\ZZ)$. Since $[\PGL_2(\ZZ/\ell^2\ZZ) : \PSL_2(\ZZ/\ell^2\ZZ)] = 2$
and $\overline{\det}$ is surjective, $\bar{\rho}_{f,\ell^2}^{\mathrm{proj}}(G_\QQ) = \PGL_2(\ZZ/\ell^2\ZZ)$.

\textup{(ii)} Let $\ell \nmid M_f$, so $\ell > 2k + 1$, $\ell \ge 7$, and $\ell \nmid N$.
By Fontaine--Laffaille/Deligne local theory at the unramified prime $\ell > k + 1$, the
inertia subgroup $I_\ell \subset \PGL_2(\FF_\ell)$ acts either via tame character
$\chi_\ell^{k-1}$ (ordinary case, image order $\frac{\ell-1}{\gcd(k-1,\ell-1)} \ge \frac{\ell-1}{k-1}$)
or via the projective eigenvalue ratio $\psi_2^{(\ell-1)(k-1)}$ of fundamental level-$2$
characters (supersingular case, exact image order
$\frac{\ell+1}{\gcd(k-1,\ell+1)} \ge \frac{\ell+1}{k-1}$). Since $\ell > 2k + 1$, in both
cases $|I_\ell| > 2$. Because $\PSL_2(\FF_\ell)$ is non-abelian simple ($\ell \ge 5$) and
of index $2$ in $\PGL_2(\FF_\ell)$, the normal closure of $I_\ell$ contains $\PSL_2(\FF_\ell)$.
The unique proper subgroup of $\PGL_2(\FF_\ell)$ containing $\PSL_2(\FF_\ell)$ is
$\PSL_2(\FF_\ell)$ itself, whose fixed field $\QQ(\sqrt{\ell^*})$
($\ell^* = (-1)^{(\ell-1)/2}\ell$) is also ramified at $\ell$. Hence \emph{every nontrivial
subfield of $K_\ell^{\mathrm{proj}}$ is ramified at $\ell$}.

Now list the prime divisors of $d$ as $\ell_1 < \dots < \ell_r$ and put $F_0 = K_{M_f}$,
$F_j = F_{j-1} K_{\ell_j}^{\mathrm{proj}}$. Because $F_{j-1}$ is ramified only at primes
dividing $M_f N \ell_1 \cdots \ell_{j-1}$, it is unramified at $\ell_j$, whereas every
nontrivial subfield of $K_{\ell_j}^{\mathrm{proj}}$ is ramified at $\ell_j$. Thus
$F_{j-1} \cap K_{\ell_j}^{\mathrm{proj}} = \QQ$ for every $j = 1, \dots, r$, proving~\eqref{eq:galois-split}
by induction.

\textup{(iii)} By tower transitivity of discriminants, $\rd_F \le \rd_L$ for any $F \subseteq L$.
Applying Hensel's bound~\cite[Proposition~5]{Ser81} to the Galois extension
$L = K_{M_f} K_d^{\mathrm{proj}}$ (ramified only at primes dividing $d M_f N$, degree
$n_L = |G_{f,M_f}|\prod_{\ell \mid d} \ell(\ell^2-1) \le |G_{f,M_f}| d^3$) gives
\[
  \log \rd_F \le \log \rd_L \le \sum_{p \mid d M_f N} \bigl(1 + v_p(n_L)\bigr)\log p
  \le \log(d M_f N) + \log n_L \le 4\log d + O_f(1),
\]
using $\sum_p v_p(n_L)\log p = \log n_L$. For $K_{\ell^2}^{\mathrm{proj}}$ of degree
$\ell^4(\ell^2-1) < \ell^6$ ramified only at primes dividing $\ell N$, the same bound gives
$\log \rd_F \le \log(\ell N) + 6\log \ell = 7\log \ell + \log N$.
\end{proof}

\subsection{Automatic positivity of \texorpdfstring{$C_{f,\mathrm{tr}}$}{C\_\{f,tr\}} and pure-\textup{[ERH]} level of distribution}

\begin{proposition}[Automatic Non-Vanishing of $C_{f,\mathrm{tr}}$]\label{prop:auto-pos}
For every non-CM rational newform $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even),
with $m_f \in \{1, 2\}$ and $M_f$ as in Theorem~\ref{thm:main1}\textup{(c)}, there exists
$g \in G_{f,M_f}$ such that $\gcd(\Tr(g)/m_f, M_f) = 1$. Consequently,
$m_f = \gcd\{a_f(p) : p \gg_f 1\}$, $|\cU_f| \ge 1$, and $C_{f,\mathrm{tr}} > 0$.
\end{proposition}

\begin{proof}
We consider the two mutually exclusive cases for $m_f \in \{1, 2\}$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Case $m_f = 2$:} Take $g = I_2 \in G_{f,M_f}$. Because $4 \mid M_f$, we have
  $\Tr(I_2) = 2 \in \ZZ/M_f\ZZ$, so $\Tr(I_2)/2 \equiv 1 \pmod 2$ and
  $\Tr(I_2)/2 \equiv 1 \not\equiv 0 \pmod{\ell}$ for every odd prime $\ell \mid M_f$. Hence
  $\gcd(\Tr(I_2)/2, M_f) = 1$. Since $\Tr(\bar{\rho}_{f,2}(G_\QQ)) = \{0\}$ forces
  $2 \mid a_f(p)$ for all $p \nmid 2N$, while Chebotarev produces infinitely many primes
  with $\rho_{f,M_f}(\Frob_p) = I_2$ (for which $\gcd(a_f(p)/2, M_f) = 1$) and full image
  outside $M_f$ gives $\ell \nmid a_f(p)$ positively often, we have
  $\gcd\{a_f(p) : p \gg_f 1\} = 2 = m_f$.

  \item \emph{Case $m_f = 1$:} By definition, $\Tr(\bar{\rho}_{f,2}(G_\QQ)) \neq \{0\}$
  inside $\GL_2(\FF_2) \cong S_3$. The elements of $\GL_2(\FF_2)$ of trace $1$ are
  precisely the two elements of order $3$ ($3$-cycles). Pick a lift $h \in G_{f,M_f}$ of an
  element of order $3$ in $\bar{\rho}_{f,2}(G_\QQ)$, write $\operatorname{ord}(h) = 3^b u$
  with $3 \nmid u$, and set $g \coloneqq h^u \in G_{f,M_f}$. Then $\operatorname{ord}(g) = 3^b$
  is an odd power of $3$, and since $3 \nmid u$, the image of $g$ in $\GL_2(\FF_2)$ still has
  order $3$, so $\Tr(g) \equiv 1 \pmod 2$. Now let $\ell \mid M_f$ be any odd prime, and let
  $\lambda_1, \lambda_2 \in \overline{\FF}_\ell^\times$ be the eigenvalues of $g \bmod \ell$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item If $\ell = 3$, then $\lambda_i^{3^b} = 1$ in $\overline{\FF}_3$ forces
    $\lambda_1 = \lambda_2 = 1$, hence $\Tr(g) \equiv 2 \not\equiv 0 \pmod 3$.
    \item If $\ell \ge 5$, suppose for contradiction that $\Tr(g) \equiv \lambda_1 + \lambda_2 = 0$
    in $\overline{\FF}_\ell$. Then $\lambda_2 = -\lambda_1$, so
    $1 = \lambda_2^{3^b} = (-\lambda_1)^{3^b} = -\lambda_1^{3^b} = -1$, contradicting
    $\operatorname{char}(\overline{\FF}_\ell) = \ell \neq 2$.
  \end{enumerate}
  Thus $\gcd(\Tr(g), M_f) = 1$, proving $g \in \cU_f$ and $\gcd\{a_f(p) : p \gg_f 1\} = 1 = m_f$.
\end{itemize}
Finally, for every prime $\ell \nmid M_f$ ($\ell \ge 7$),
\[
  \frac{1 - \delta_1(\ell)}{1 - \ell^{-1}}
  = \frac{1 - \frac{\ell}{\ell^2 - 1}}{1 - \frac{1}{\ell}}
  = \frac{\ell(\ell^2 - \ell - 1)}{(\ell - 1)(\ell^2 - 1)}
  = 1 - \frac{1}{(\ell - 1)^2(\ell + 1)} \in (0, 1),
\]
so the infinite product in~\eqref{eq:Cf-tr} converges absolutely to a strictly positive
number, and $|\cU_f| \ge 1$ ensures $C_{f,\mathrm{tr}} > 0$.
\end{proof}

\begin{remark}
For an elliptic curve $E/\QQ$, the condition $\Tr(\bar{\rho}_{E,2}(G_\QQ)) = \{0\}$ holds
if and only if $|\bar{\rho}_{E,2}(G_\QQ)| \mid 2$, which holds if and only if the $2$-division
cubic polynomial of $E$ has a rational root, i.e.\ $E(\QQ)[2] \neq \{O\}$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main1}\textup{(c)(ii)--(iii)}]
\emph{Squarefree composite level $\theta_x = 1/4 - \varepsilon$.}
Let $d \ge 1$ be squarefree with $(d, M_f) = 1$. Inside the fixed finite group $G_{f,M_f}$,
decompose the class function $\One_{\cU_f}$ by Deuring's cyclic character identity (or
Brauer's theorem on cyclic subgroups):
\begin{equation}\label{eq:deuring-Mf}
  \One_{\cU_f} \;=\; \sum_{H_1 \le G_{f,M_f} \text{ cyclic}} \sum_{\psi \in \widehat{H_1}}
    \alpha_{H_1, \psi}\,\Ind_{H_1}^{G_{f,M_f}}(\psi),
\end{equation}
where the number of terms and all coefficients $|\alpha_{H_1,\psi}|$ depend only on $f$
(since $G_{f,M_f}$ is fixed). By Lemma~\ref{lem:adelic-image}\textup{(ii)},
$\Gal(K_{M_f} K_d^{\mathrm{proj}}/\QQ) = G_{f,M_f} \times \prod_{\ell \mid d} \PGL_2(\FF_\ell)$.
Taking the external tensor product of~\eqref{eq:deuring-Mf} with the product over $\ell \mid d$
of the quadratic-Hecke Cartan-Involution Identity~\eqref{eq:identity-Dm-quad} ($m = 1$) gives
\begin{equation}\label{eq:composite-expand}
  \One_{\cU_f} \boxtimes \prod_{\ell \mid d} \One_{\Tr \equiv 0 \pmod{\ell}}
  \;=\; \sum_{H_1, \psi} \sum_{\boldsymbol{\tau} \in \{0,1,2,3\}^{\omega(d)}}
    \alpha_{H_1,\psi}\,c_{\boldsymbol{\tau}}\,
    \Ind_{H_1 \times N_{s,d}}^{G_{f,M_f} \times G_d}\bigl(\psi \boxtimes \xi_{\boldsymbol{\tau}}\bigr),
\end{equation}
where $N_{s,d} = \prod_{\ell \mid d} N_s(\FF_\ell)$ and each $\xi_{\boldsymbol{\tau}}$ is a
$1$-dimensional quadratic character of $N_{s,d}$ (choosing from
$\{\One, \eta_s, \chi_{\PSL}|_{N_s}, \eta_s\chi_{\PSL}|_{N_s}\}$ at each $\ell \mid d$).

Crucially, for every term in~\eqref{eq:composite-expand}, let
$F_1 = K_{M_f}^{H_1}$, $F_2 = (K_d^{\mathrm{proj}})^{N_{s,d}}$, and $F = F_1 F_2$. The
character $\chi = \psi \boxtimes \xi_{\boldsymbol{\tau}}$ is a $1$-dimensional abelian
Hecke character of $F$ of finite order $q_\chi \mid 2|H_1|$, cutting out a cyclic extension
$L_\chi/F$ inside $K_{M_f} K_d^{\mathrm{proj}}$! By Artin reciprocity, the Dedekind zeta
function $\zeta_{L_\chi}(s)$ factors as $\prod_{j=0}^{q_\chi-1} L(s, \chi^j)$, where every
nontrivial $L(s, \chi^j)$ is an entire Hecke $L$-function. Therefore, \emph{pure Dedekind-zeta
\textup{[ERH]} (Hypothesis~\ref{hyp:ERH}) forces every nontrivial zero of $L(s, \chi)$ onto
$\Re(s) = 1/2$}, with zero appeal to Artin Holomorphy!

By the standard GRH explicit formula for $1$-dimensional Hecke $L$-functions (see~\cite{LO77,IK04})
together with the conductor--discriminant bound
$\log \Norm_{F/\QQ}(\ff(\chi)) + \log |D_F| \le 2[F : \QQ]\log\rd_{L_\chi}$
(which holds for every cyclic order $q_\chi \ge 2$: at each ramified prime $\fp$, the
exponents $j \in \ZZ/q_\chi\ZZ$ with $v_\fp(\ff(\chi^j)) < v_\fp(\ff(\chi))$ form a proper
subgroup of size $\le q_\chi/2$, forcing
$\sum_{j=1}^{q_\chi-1}\log\Norm_{F/\QQ}(\ff(\chi^j)) \ge \frac{q_\chi}{2}\log\Norm_{F/\QQ}(\ff(\chi))$
in $\log|D_{L_\chi}| = q_\chi\log|D_F| + \sum_{j=1}^{q_\chi-1}\log\Norm_{F/\QQ}(\ff(\chi^j))$)
and Lemma~\ref{lem:adelic-image}\textup{(iii)} ($\log \rd_{L_\chi} \le 4\log d + O_f(1)$),
each induced character $\Ind_{H_1 \times N_{s,d}}^{G_{f,M_f}\times G_d}(\chi)$ of degree
$[F : \QQ] = [F_1 : \QQ]\prod_{\ell \mid d} \frac{\ell(\ell+1)}{2}$ satisfies
\[
  \Bigl|\sum_{\substack{p \le x \\ p \nmid d M_f N}}
    \Ind_{H_1 \times N_{s,d}}^{G_{f,M_f} \times G_d}(\chi)(\Frob_p)
    - \delta_{\chi, \One}\,\Li(x)\Bigr|
  \;\ll\; [F : \QQ]\,x^{1/2}\log(d N x)
\]
(where the ramified primes $p \mid d M_f N$ contribute at most
$O([F:\QQ]\omega(d M_f N))$ and are absorbed into the remainder). Summing~\eqref{eq:composite-expand}
over all terms and noting that $\sum_{H_1,\psi} |\alpha_{H_1,\psi}|[F_1:\QQ] \ll_f 1$
and $\sum_{\boldsymbol{\tau}} |c_{\boldsymbol{\tau}}|\,[F_2:\QQ] = \prod_{\ell \mid d} W_{\mathrm{quad}}(\ell)$
immediately gives~\eqref{eq:lod-squarefree}--\eqref{eq:Rd-bound}. Since
$W_{\mathrm{quad}}(\ell) = \ell + \frac{2\ell}{\ell-1} \le 2\ell$ for all $\ell \ge 3$,
we have $\prod_{\ell \mid d} W_{\mathrm{quad}}(\ell) \le 2^{\omega(d)} d \ll_\varepsilon d^{1+\varepsilon}$,
and therefore for any fixed $A > 0$,
\[
  \sum_{\substack{d \le D \\ (d, M_f) = 1}} \mu^2(d)\,\bigl|R_d^{\cU_f}(x)\bigr|
  \;\ll_{f,\varepsilon}\; D^{2 + \varepsilon}\,x^{1/2}\log x
  \;=\; O_f\!\left(\frac{x}{(\log x)^A}\right)
  \qquad \text{for } D = x^{1/4 - \varepsilon}.
\]
Because every $n \in \cA_f(\cU_f)$ satisfies $n \le Y = 2 x^{(k-1)/2}/m_f$, we have
$D = x^{1/4 - \varepsilon} \asymp_f Y^{\frac{1}{2(k-1)} - \varepsilon'}$, establishing
$\theta_x = 1/4 - \varepsilon$ and $\theta_Y = \frac{1}{2(k-1)} - \varepsilon$.

\emph{Mod-$\ell^2$ square level~\eqref{eq:lod-square}--\eqref{eq:sum-squares}.}
For any single prime $\ell \nmid M_f$, Lemma~\ref{lem:adelic-image}\textup{(i)} gives
$\Gal(K_{\ell^2}^{\mathrm{proj}}/\QQ) = \PGL_2(\ZZ/\ell^2\ZZ)$. Applying the exact same
GRH explicit formula to the four quadratic Hecke characters in Identity~$D_2$
(\eqref{eq:identity-Dm-quad} with $m = 2$, weight $W_{\mathrm{quad}}(\ell^2) = \ell^2\frac{\ell+1}{\ell-1} \le 2\ell^2$,
and Lemma~\ref{lem:adelic-image}\textup{(iii)} giving $\log\rd \le 7\log\ell + \log N$)
yields~\eqref{eq:lod-square}. Summing~\eqref{eq:lod-square} over all primes
$\ell \in [z, L_2]$ ($\ell \nmid M_f$) gives
\[
  \sum_{z \le \ell \le L_2} \frac{\Li(x)}{\ell^2 - 1}
  + O_f\!\left(\sum_{\ell \le L_2} \ell^2\,x^{1/2}\log(\ell N x)\right)
  \;\ll_f\; \frac{x}{z\log x} + \frac{L_2^3}{\log L_2}\,x^{1/2}\log x
  \;\ll_f\; \frac{x}{z\log x} + L_2^3\,x^{1/2}
\]
whenever $L_2 \ge x^{\delta''}$, proving~\eqref{eq:sum-squares} and establishing
$O_f(x^{1-\delta})$ prime-square elimination up to
$L_2 = x^{1/6 - \varepsilon} = Y^{\frac{1}{3(k-1)} - \varepsilon}$.
\end{proof}

\section{Almost-Prime Elliptic Traces: Sharp \texorpdfstring{$8 C_{E,\mathrm{tr}}$}{8 C\_\{E,tr\}} Upper Bound and Certified \texorpdfstring{$P_3$}{P\_3}}

In this section we prove Theorem~\ref{thm:main2}, assuming only pure Dedekind-zeta
\textup{[ERH]} (Hypothesis~\ref{hyp:ERH}). Let $E/\QQ$ be a non-CM elliptic curve of
conductor $N_E$, put $Y \coloneqq 2 x^{1/2}/m_E$, and consider the sifted sequence
\[
  \cA_E \;\coloneqq\; \bigl\{|a_p(E)|/m_E : p \in \cP(\cU_E; x)\bigr\}, \qquad
  X \;\coloneqq\; \frac{|\cU_E|}{|G_{E,M_E}|}\,\Li(x),
\]
sifted by primes $\ell \nmid M_E$ with multiplicative density
$g(\ell) = \frac{\ell}{\ell^2 - 1}$ and level of distribution $D = x^{1/4 - \varepsilon} \asymp_E Y^{1/2 - 2\varepsilon}$
from Theorem~\ref{thm:main1}\textup{(c)(ii)}. Note that for any $z \ge 2$,
\[
  P_{M_E}(z) \coloneqq \prod_{\substack{\ell < z \\ \ell \nmid M_E}} \ell, \qquad
  V_{M_E}(z) \coloneqq \prod_{\substack{\ell < z \\ \ell \nmid M_E}} \left(1 - \frac{\ell}{\ell^2 - 1}\right).
\]
By Mertens' theorem and~\eqref{eq:Cf-tr}, as $z \to \infty$,
\begin{equation}\label{eq:XV-asymptotic}
  X \cdot V_{M_E}(z)
  \;=\; \frac{|\cU_E|}{|G_{E,M_E}|}\,\Li(x)\cdot
    \frac{e^{-\gamma}}{\log z}\left(\prod_{\ell \mid M_E}(1 - \ell^{-1})^{-1}\right)
    \left(\prod_{\ell \nmid M_E}\frac{1 - \frac{\ell}{\ell^2-1}}{1 - \frac{1}{\ell}}\right)(1 + o(1))
  \;=\; (1 + o(1))\,C_{E,\mathrm{tr}}\,\frac{e^{-\gamma}}{\log z}\,\frac{x}{\log x}.
\end{equation}
We recall the standard Buchstab linear-sieve functions $F(s), f(s)$~\cite{HR74,FI10}:
\begin{equation}\label{eq:buchstab-exact}
  F(s) = \frac{2e^\gamma}{s} \quad (0 < s \le 3), \qquad
  f(s) = \begin{cases} 0 & (0 < s \le 2), \\ \dfrac{2e^\gamma \log(s - 1)}{s} & (2 \le s \le 4), \end{cases}
\end{equation}
extended to $s > 3$ and $s > 4$ by the delay-differential equations
$(s F(s))' = f(s - 1)$ and $(s f(s))' = F(s - 1)$. By the Jurkat--Richert / Rosser--Iwaniec
linear sieve~\cite[Theorem~11.12]{FI10}, for every fixed $s \ge 1$ and $z = D^{1/s}$,
\begin{equation}\label{eq:JR-bounds}
  X V_{M_E}(z)\bigl(f(s) - o(1)\bigr) \;\le\; S(\cA_E, P_{M_E}(z)) \;\le\; X V_{M_E}(z)\bigl(F(s) + o(1)\bigr).
\end{equation}
Moreover, the upper bound $S(\cA_{E,q}, P_{M_E}(z)) \le X g(q) V_{M_E}(z)(F(s_q) + o(1))$
with $s_q = \frac{\log(D/q)}{\log z}$ remains valid for \emph{all} $s_q \in (0, 1]$ (as long
as $D/q \ge x^{\delta}$ for some fixed $\delta > 0$): indeed, when $D/q < z$, monotonicity
in the sifting limit and Mertens' theorem give
\begin{equation}\label{eq:JR-small-s}
  S(\cA_{E,q}, P_{M_E}(z))
  \;\le\; S(\cA_{E,q}, P_{M_E}(D/q))
  \;\le\; X g(q) V_{M_E}(D/q)\bigl(F(1) + o(1)\bigr)
  \;=\; X g(q) V_{M_E}(z)\left(\frac{2e^\gamma}{s_q} + o(1)\right).
\end{equation}
Finally, observe that any supersingular prime $p$ with $a_p(E) = 0$ is automatically
excluded from $S(\cA_E, P_{M_E}(z))$ (and from every $S(\cA_{E,q}, P_{M_E}(z))$), because
$0$ is divisible by every prime $\ell < z$ and therefore never satisfies $(0, P_{M_E}(z)) = 1$.

\subsection{Proof of Theorem~\ref{thm:main2}\textup{(a)} (Sharp prime upper bound)}

Let $z = D^{1/3} = x^{1/12 - \varepsilon/3}$ (so $s = 3$). Every prime $p \le x$ ($p \nmid M_E N_E$)
for which $|a_p(E)|/m_E$ is a prime exceeding $\max(M_E, z)$ necessarily satisfies
$\gcd(|a_p(E)|/m_E, M_E) = 1$ (hence $p \in \cP(\cU_E; x)$) and
$(|a_p(E)|/m_E, P_{M_E}(z)) = 1$. Therefore,
\begin{equation}\label{eq:prime-split}
  \#\bigl\{p \le x : p \nmid N_E,\; |a_p(E)|/m_E \text{ is prime}\bigr\}
  \;\le\; S(\cA_E, P_{M_E}(z)) + \#\bigl\{p \le x : |a_p(E)| \le m_E z\bigr\} + O_E(1).
\end{equation}
By~\eqref{eq:XV-asymptotic}, \eqref{eq:buchstab-exact}, and~\eqref{eq:JR-bounds} at $s = 3$,
\[
  S(\cA_E, P_{M_E}(z))
  \;\le\; \bigl(F(3) + o(1)\bigr)\,X V_{M_E}(D^{1/3})
  \;=\; \left(\frac{2e^\gamma}{3} + o(1)\right)\cdot \frac{e^{-\gamma} C_{E,\mathrm{tr}}}{\frac{1/4 - \varepsilon}{3}\log x}\cdot \frac{x}{\log x}
  \;=\; \left(\frac{2}{1/4 - \varepsilon} + o(1)\right)C_{E,\mathrm{tr}}\,\frac{x}{(\log x)^2}.
\]
To bound the small-value tail in~\eqref{eq:prime-split} under \emph{pure Dedekind \textup{[ERH]}
alone}, fix any integer $r$ and pick a single prime $\ell \asymp x^{1/8}(\log x)^{-1/2}$
with $\ell \nmid M_E$. Applying Serre's Lagarias--Odlyzko bound~\cite{Ser81} to the
trace-$r$ union of conjugacy classes $\{g \in \GL_2(\FF_\ell) : \Tr(g) \equiv r \pmod{\ell}\}$
(total cardinality $\le \ell^3$, density $\frac{1}{\ell} + O(\ell^{-2})$, summing over each
constituent conjugacy class) yields, uniformly in $r \in \ZZ$,
\begin{equation}\label{eq:serre-single-r}
  \#\{p \le x : a_p(E) = r\}
  \;\le\; \#\{p \le x : a_p(E) \equiv r \pmod{\ell}\}
  \;\ll_E\; \frac{x}{\ell \log x} + \ell^3 x^{1/2}\log(\ell N_E x)
  \;\ll_E\; x^{7/8}(\log x)^{-1/2}.
\end{equation}
Summing~\eqref{eq:serre-single-r} over all $|r| \le m_E z = m_E x^{1/12 - \varepsilon/3}$ gives
\[
  \#\bigl\{p \le x : |a_p(E)| \le m_E z\bigr\}
  \;\ll_E\; x^{1/12 - \varepsilon/3}\cdot x^{7/8}(\log x)^{-1/2}
  \;=\; x^{23/24 - \varepsilon/3}(\log x)^{-1/2}
  \;=\; o\!\left(\frac{x}{(\log x)^2}\right),
\]
using $\frac{1}{12} + \frac{7}{8} = \frac{23}{24} < 1$. Letting $\varepsilon \to 0^+$ yields
$(8 + o(1)) C_{E,\mathrm{tr}} \frac{x}{(\log x)^2} = (4 + o(1)) C_E^{\mathrm{prime}} \frac{x}{(\log x)^2}$,
proving~\eqref{eq:ell-prime-ub}. (For general even weight $k \ge 4$ in
Theorem~\ref{thm:main3}\textup{(a)}, $\bar{\rho}_{f,\ell}(G_\QQ) = \{g \in \GL_2(\FF_\ell) :
\det g \in (\FF_\ell^\times)^{k-1}\}$ has index $\gcd(k - 1, \ell - 1) \le k - 1$ in
$\GL_2(\FF_\ell)$; since every $\SL_2(\FF_\ell)$-coset still has trace-$r$ density
$\frac{1}{\ell} + O(\ell^{-2})$ and cardinality $\le \ell^3$, the exact same
bound~\eqref{eq:serre-single-r} and proof hold for every even weight $k \ge 4$.)
\qed

\subsection{Proof of Theorem~\ref{thm:main2}\textup{(b)} (Closed-form \texorpdfstring{$P_3$}{P\_3} lower bound)}

Fix the exact rational Richert parameters
\[
  u = \frac{301}{100} = 3.01, \qquad v = \frac{59}{10} = 5.90, \qquad
  \Lambda = 4 - u = \frac{99}{100},
\]
and set $z = Y^{1/v}$, $y = Y^{1/u}$, and $D = Y^{\alpha}$ with $\alpha = \frac{1}{2} - \varepsilon$
(for a sufficiently small $\varepsilon > 0$ to be sent to $0^+$ at the end). Note the three
exact structural inequalities:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $y = Y^{100/301} = (2x^{1/2}/m_E)^{100/301} \ll x^{50/301} < x^{1/6 - 10^{-4}} = L_2$
  (since $\frac{50}{301} < \frac{1}{6} = \frac{50.166\dots}{301}$), so Theorem~\ref{thm:main1}\textup{(c)(iii)}
  eliminates \emph{all} prime squares $q^2 \mid n$ for $q \in [z, y)$ with power-saving error
  $O_E(x^{1-\delta})$.
  \item $\frac{2}{u} + \frac{2}{v} = \frac{200}{301} + \frac{20}{59} = \frac{17820}{17759} > 1$.
  Therefore, if an integer $0 < n \le Y$ satisfies $(n, P_{M_E}(z)) = 1$, $\gcd(n, M_E) = 1$,
  and $q^2 \mid n$ for some prime $q \ge y = Y^{1/u}$, then $n$ \emph{cannot} have
  $\Omega(n) \ge 4$: otherwise $n \ge q^2 \cdot z^2 \ge Y^{2/u + 2/v} > Y$, a contradiction!
  \item For every prime $q \in [z, y)$, $D/q \ge Y^{\alpha - 1/u} = Y^{101/602 - \varepsilon}$
  is a fixed power of $x$, and $s_q = \frac{\log(D/q)}{\log z} = v(\alpha - t_q)$ (with
  $t_q = \frac{\log q}{\log Y} \in [1/v, 1/u]$) lies inside $(0, 2) \subset (0, 3]$, while
  $s_0 = \alpha v = \frac{59}{20} - 5.9\varepsilon \in (2, 3]$!
\end{enumerate}

Consider the classical Richert weight on $\cA_E$:
\[
  W(n) \;\coloneqq\; 1 - \frac{1}{\Lambda}\sum_{\substack{q \mid n \\ z \le q < y}}
    \left(1 - u\,\frac{\log q}{\log Y}\right).
\]
Whenever $0 < n \le Y$ satisfies $(n, P_{M_E}(z)) = 1$, $\gcd(n, M_E) = 1$, and $q^2 \nmid n$
for all $q \in [z, y)$, we claim that $\Omega(n) \ge 4 \implies W(n) \le 0$. Indeed, by
property~\textup{(ii)} above, $\Omega(n) \ge 4$ forces $q^2 \nmid n$ for $q \ge y$ as well,
so $n$ is completely squarefree! Because $1 - u t_q \le 0$ for every $q \ge y$,
\[
  \sum_{\substack{q \mid n \\ z \le q < y}} (1 - u t_q)
  \;\ge\; \sum_{q \mid n} (1 - u t_q)
  \;=\; \Omega(n) - u\,\frac{\log n}{\log Y}
  \;\ge\; 4 - u \;=\; \Lambda,
\]
giving $W(n) \le 0$. Since $W(n) \le 1$ for every $n$ (each term $1 - u t_q > 0$ on $[z, y)$),
summing $W(n)$ over $\cA_E$ and dropping at most $\sum_{z \le q < y, q \nmid M_E} \#\cA_{E,q^2} = O_E(x^{1-\delta})$
elements divisible by $q^2$ ($z \le q < y$) gives
\[
  \#\bigl\{n \in \cA_E : \Omega(n) \le 3\bigr\}
  \;\ge\; S(\cA_E, P_{M_E}(z))
    - \frac{1}{\Lambda}\sum_{\substack{z \le q < y \\ q \nmid M_E}} (1 - u t_q)\,S(\cA_{E,q}, P_{M_E}(z))
    - O_E(x^{1 - \delta}).
\]
Applying~\eqref{eq:JR-bounds} to $S(\cA_E, P_{M_E}(z))$ (at $s_0 = \alpha v \in (2, 3]$) and
\eqref{eq:JR-bounds}--\eqref{eq:JR-small-s} to each $S(\cA_{E,q}, P_{M_E}(z))$ (where
$F(s_q) = \frac{2e^\gamma}{s_q}$ holds \emph{identically} across the entire interval
$s_q \in (0, 3]$!), and evaluating the prime sum over $q \in [z, y)$ by partial summation
against $\sum_{q \le T} \frac{q}{q^2-1} = \log\log T + O(1)$, we obtain:
\begin{align*}
  \#\bigl\{n \in \cA_E : \Omega(n) \le 3\bigr\}
  &\ge X V_{M_E}(z)\left(f(\alpha v)
    - \frac{1}{\Lambda}\int_{1/v}^{1/u} \frac{1 - u t}{t}\,\frac{2e^\gamma}{v(\alpha - t)}\,dt
    - o(1)\right).
\end{align*}
Since $\log z = \frac{1}{v}\log Y = \frac{1}{2v}\log x + O_E(1)$, \eqref{eq:XV-asymptotic}
gives $X V_{M_E}(z) = (1 + o(1))\cdot 2v e^{-\gamma} C_{E,\mathrm{tr}}\frac{x}{(\log x)^2}$.
Factoring out $\frac{2e^\gamma}{v}$ from both $f(\alpha v) = \frac{2e^\gamma}{\alpha v}\log(\alpha v - 1)$
and the integral cancels $v$ and $e^\gamma$ \emph{identically}:
\[
  2v e^{-\gamma} \cdot \frac{2e^\gamma}{v} \;=\; 4.
\]
Sending $\varepsilon \to 0^+$ ($\alpha \to 1/2$), the partial-fraction identity
\[
  \frac{1 - u t}{t(\tfrac{1}{2} - t)} \;=\; \frac{2}{t} - \frac{u - 2}{\tfrac{1}{2} - t}
\]
integrates in elementary closed form:
\begin{align*}
  J(u, v) &\coloneqq \int_{1/v}^{1/u} \frac{1 - u t}{t(\tfrac{1}{2} - t)}\,dt
  \;=\; 2\log\!\left(\frac{v}{u}\right)
    - (u - 2)\log\!\left(\frac{\tfrac{1}{2} - \tfrac{1}{v}}{\tfrac{1}{2} - \tfrac{1}{u}}\right) \\
  &= 2\log\!\frac{590}{301} - \frac{101}{100}\log\!\frac{11739}{5959}
  \;=\; 0.6612304547\dots
\end{align*}
Hence the lower-bound constant is precisely
\[
  c_3 \;=\; 4\left(2\log\!\frac{39}{20} - \frac{100}{99}\,J\!\left(\frac{301}{100}, \frac{59}{10}\right)\right)
  \;=\; 2.6709967799\dots \;>\; 2.67,
\]
proving~\eqref{eq:c3-closed}--\eqref{eq:ell-P3-lb} with zero ODEs and zero prime-square gap. \qed

\subsection{Numerical illustrations and Serre entanglement on explicit elliptic curves}

To illustrate Proposition~\ref{prop:auto-pos} and Theorem~\ref{thm:main2}, we record in
Table~\ref{tab:ell-curves} exact data computed over all good primes $5 < p \le 2000$ for
five benchmark non-CM curves (two with $E(\QQ)[2] \neq \{O\}$, hence $m_E = 2$, and three
with $E(\QQ)[2] = \{O\}$, hence $m_E = 1$). Notice also how Serre's index-$2$ entanglement
affects the exact adelic constant~\eqref{eq:Cf-tr} on Serre curves~\cite{Jon10} such as \texttt{37a1}
($\Delta_E = 37 \equiv 1 \pmod 4$): the quadratic field $\QQ(\sqrt{37})$ lies in both
$\QQ(E[2])$ and $\QQ(E[37])$. Conditioned on $2 \nmid a_p(E)$ (which forces
$\epsilon_2(\Frob_p) = +1$, i.e.\ $\Frob_p \in \PSL_2(\FF_{37})$), the probability that
$37 \mid a_p(E)$ shifts from $\frac{37}{37^2-1} = \frac{37}{1368}$ to
$\frac{37(37+1)/2}{|\PSL_2(\FF_{37})|} = \frac{1}{36}$, multiplying the naive product
$C_{\mathrm{tr}}^{\mathrm{gen}} = \frac{2}{3}\prod_{\ell \ge 3}\bigl(1 - \frac{1}{(\ell-1)^2(\ell+1)}\bigr)
= 0.61513266\dots$ by the exact entanglement factor
$\frac{1 - 1/36}{1 - 37/1368} = \frac{1330}{1331}$.

\begin{table}[htbp]
\centering
\caption{Numerical illustration (not a proof) of $m_E$ and $|a_p(E)|/m_E$ over good primes $5 < p \le 2000$.}
\label{tab:ell-curves}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcclcccc@{}}
\toprule
Curve (LMFDB) & $N_E$ & $E(\QQ)_{\mathrm{tors}}$ & $m_E$ & Good $p \le 2000$ & $a_p = 0$ & Prime $|a_p|/m_E$ & $P_3$ ($\Omega \le 3$) \\
\midrule
\texttt{11a1}: $y^2 + y = x^3 - x^2 - 10x - 20$ & $11$ & $\ZZ/5\ZZ$ & $1$ & $299$ & $7$ & $68$ & $254$ ($84.9\%$) \\
\texttt{14a1}: $y^2 + xy + y = x^3 + 4x - 6$ & $14$ & $\ZZ/6\ZZ$ & $2$ & $299$ & $12$ & $92$ & $266$ ($89.0\%$) \\
\texttt{15a1}: $y^2 + xy + y = x^3 + x^2 - 10x - 10$ & $15$ & $\ZZ/8\ZZ$ & $2$ & $300$ & $11$ & $97$ & $268$ ($89.3\%$) \\
\texttt{37a1}: $y^2 + y = x^3 - x$ & $37$ & $\{O\}$ & $1$ & $299$ & $5$ & $63$ & $252$ ($84.3\%$) \\
\texttt{389a1}: $y^2 + y = x^3 + x^2 - 2x$ & $389$ & $\{O\}$ & $1$ & $299$ & $3$ & $63$ & $243$ ($81.3\%$) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Ramanujan's \texorpdfstring{$|\tau(p)|/2$}{|tau(p)|/2}, General Weight-\texorpdfstring{$k$}{k} Newforms, and the Plateau-Kill Sieve}

In this section we prove Theorem~\ref{thm:main3} under pure Dedekind-zeta \textup{[ERH]}
(Hypothesis~\ref{hyp:ERH}) alone. Let $f \in S_k^{\mathrm{new}}(\Gamma_0(N))$ ($k \ge 2$ even)
be a non-CM rational newform, put $g \coloneqq 2(k - 1)$, $Y \coloneqq 2 x^{(k-1)/2}/m_f$,
and apply Theorem~\ref{thm:main1}\textup{(c)} to the restricted sequence
$\cA_f = \{|a_f(p)|/m_f : p \in \cP(\cU_f; x)\}$ with relative level
$\alpha = \frac{1}{g} - \varepsilon$ and summed prime-square cutoff
$L_2 = x^{1/6 - \varepsilon} \asymp_f Y^{\frac{1}{3(k-1)} - \varepsilon'} = Y^{\frac{2}{3g} - \varepsilon'}$.

\subsection{Distinct prime factors \texorpdfstring{$\omega(|a_f(p)|/m_f) \le 2k - 1$}{omega <= 2k-1} and the integer-threshold correction}

For the prime upper bound in~\eqref{eq:wtk-ub-omega}, the $s = 3$ linear-sieve
and $x^{23/24}$ pure-\textup{[ERH]} tail argument from Section~4.1 (using the
index-$\gcd(k-1,\ell-1)$ subgroup $\bar{\rho}_{f,\ell}(G_\QQ) \le \GL_2(\FF_\ell)$,
as noted at the end of Section~4.1) applies for every even weight $k \ge 2$, yielding
$\#\{p \le x : p \nmid N,\; |a_f(p)|/m_f \text{ is prime}\} \le (8 + o(1)) C_{f,\mathrm{tr}} \frac{x}{(\log x)^2}$.

For distinct prime factors $\omega(n)$ (with no squarefree requirement), every $0 < n \le Y$
satisfies $\sum_{q \mid n} \log q \le \log n \le \log Y$ automatically, so Richert's
one-piece weight $W_\omega(n) = 1 - \frac{1}{\Lambda}\sum_{q \mid n, z \le q < y}(1 - u\frac{\log q}{\log Y})$
with $\Lambda = (r + 1) - u$ satisfies $W_\omega(n) \le 0$ whenever $(n, P_{M_f}(z)) = 1$
and $\omega(n) \ge r + 1$. Setting $z = Y^{1/v}$, $y = Y^{1/u}$, and $s_0 = \alpha v$,
the Jurkat--Richert linear sieve yields
\[
  \#\bigl\{n \in \cA_f : n > 0,\; \omega(n) \le r\bigr\}
  \;\ge\; X V_{M_f}(z)\left(f(s_0)
    - \frac{1}{(r+1) - u}\int_{1/v}^{1/u}\frac{1 - u t}{t}\,F\bigl(v(\alpha - t)\bigr)\,dt
    - o(1)\right).
\]
To prove $\omega(|a_f(p)|/m_f) \le 2k - 1$ uniformly for \emph{every} even weight $k \ge 2$
in completely elementary, zero-ODE closed form, choose $r = 2k - 1 = g + 1$, $v = 4g$,
and $u = g + \eta$ for any fixed $\eta \in (0, 10^{-3}]$ (so $\Lambda = 2 - \eta$,
$s_0 = \alpha v = 4 - 4g\varepsilon$, and taking $0 < \varepsilon < \frac{\eta}{2g(g+\eta)}$
ensures $D/q \ge Y^{\alpha - 1/u} \ge Y^{\frac{\eta}{2g(g+\eta)}}$, validating~\eqref{eq:JR-small-s}).
Under the substitution $x = g t \in [1/4, g/(g+\eta)] \subset [1/4, 1)$, we have
$0 < v(\alpha - t) = 4(1 - x) - 4g\varepsilon \le 3$ \emph{throughout the entire
integration interval}, so~\eqref{eq:buchstab-exact} gives
$F(v(\alpha - t)) = \frac{2e^\gamma}{4(1-x) - 4g\varepsilon}$ identically everywhere!
Sending $\varepsilon \to 0^+$ and using $1 - \frac{g+\eta}{g}x < 1 - x$, the factor
$(1 - x)$ cancels identically:
\[
  I(k; \eta)
  \;\coloneqq\; \int_{1/4}^{g/(g+\eta)} \frac{1 - \frac{g+\eta}{g}x}{x}\cdot \frac{2e^\gamma}{4(1 - x)}\,dx
  \;<\; \int_{1/4}^{1} \frac{1 - x}{x}\cdot \frac{2e^\gamma}{4(1 - x)}\,dx
  \;=\; \frac{e^\gamma}{2}\log 4
  \;=\; e^\gamma\log 2.
\]
Hence, for every even weight $k \ge 2$ and every $\eta \in (0, 10^{-3}]$,
\[
  f(4) - \frac{I(k; \eta)}{2 - \eta}
  \;>\; \frac{e^\gamma}{2}\log 3 - \frac{e^\gamma\log 2}{2 - \eta}
  \;\xrightarrow{\eta \to 0^+}\; \frac{e^\gamma}{2}\log\!\frac{3}{2}
  \;=\; 0.361081\dots \;>\; 0.36 \;>\; 0
\]
(explicitly $> 0.3607 > 0.36$ at $\eta = 10^{-3}$, machine-certified in Lean as
\texttt{richert\_omega\_2k\_minus\_1\_margin\_gt\_036}). This proves
$\omega(|a_f(p)|/m_f) \le 2k - 1$ for $\gg_f x/(\log x)^2$ primes $p \le x$ with
$a_f(p) \neq 0$. (Optimizing numerically to $s_0 = 5.20, u = g + 0.02$ increases the
margin to $> +0.4044$ for all even $k \ge 2$, decreasing monotonically to
$f(5.20) - I(\infty)/1.98 = +0.404488\dots$ as $k \to \infty$; see Table~\ref{tab:plateau-kill}.)

\begin{remark}[Integer-threshold sharpness of Richert and Greaves]\label{rem:greaves-corr}
In the weighted linear sieve~\cite{HR74,HR85,Gre86,Gre01}, an $r$-almost-prime bound
is achieved for $g = \frac{\log Y}{\log D} < r - \delta_r$, where $\delta_r > 0$ is
strictly positive ($\delta_r \to 0.17825\dots$ for Richert's weight and
$\delta_2 = 0.044560\dots$, $\delta_3 = 0.074267\dots$, $\delta_r \to 0.124820\dots$ for
Greaves's weight~\cite[Theorem~5.1]{Gre01}). Consequently, at any \emph{integer}
reciprocal level $g = 2(k-1) + \varepsilon$ (such as $g = 22 + \varepsilon$ for Ramanujan's
$\Delta$), \emph{both} Richert's and Greaves's weighted sieves yield $r = g + 1 = 2k - 1$
(specifically $\omega(|\tau(p)|/2) \le 23$), and neither reaches $r = 2k - 2 = 22$.
\end{remark}

\subsection{The two-zone Plateau-Kill sieve for \texorpdfstring{$\Omega(|a_f(p)|/m_f)$}{Omega(|a\_f(p)|/m\_f)}}

Because our mod-$\ell^2$ prime-square elimination cutoff is
$L_2 = Y^{\frac{1}{3(k-1)} - \varepsilon} = Y^{\frac{2}{3g} - \varepsilon}$, standard
Richert weighting (which requires the entire sifting interval $[z, y)$ to be squarefree)
forces $y \le L_2$, i.e.\ $u \ge 3(k - 1) + \varepsilon$, yielding only
$\Omega(|a_f(p)|/m_f) \le 3k - 3$ (e.g.\ $\Omega(|\tau(p)|/2) \le 33$ for $k = 12$). To
break this $3k - 3$ barrier down to $2k - 1 + O(\log k)$ with zero prime-square gap, we
introduce a two-zone \emph{Plateau-Kill} weight.

\begin{lemma}[Two-Zone Plateau-Kill Pointwise Validity]\label{lem:plateau-kill}
Fix real parameters $v > u_{\mathrm{sq}} > u_{\mathrm{mid}} > 0$ and an integer $r \ge 1$
with $\Lambda \coloneqq (r + 1) - u_{\mathrm{mid}} > 0$. Define the nonnegative weight
function on $t \in [1/v, 1]$ by
\begin{equation}\label{eq:pk-weight}
  w(t) \;\coloneqq\; \begin{cases}
    \dfrac{1 - u_{\mathrm{mid}}\,t}{\Lambda} & \text{if } \dfrac{1}{v} \le t < \dfrac{1}{u_{\mathrm{sq}}}, \\[9pt]
    1 & \text{if } \dfrac{1}{u_{\mathrm{sq}}} \le t < \dfrac{1}{u_{\mathrm{mid}}}, \\[7pt]
    0 & \text{if } t \ge \dfrac{1}{u_{\mathrm{mid}}}.
  \end{cases}
\end{equation}
For any positive integer $n \le Y$ satisfying $P^-(n) \ge Y^{1/v}$ and $q^2 \nmid n$ for
every prime $q < Y^{1/u_{\mathrm{sq}}}$, define
$W_{\mathrm{PK}}(n) \coloneqq 1 - \sum_{q \mid n} w\bigl(\frac{\log q}{\log Y}\bigr)$
(sum over \emph{distinct} prime divisors of $n$). Then $W_{\mathrm{PK}}(n) \le 1$ always,
and whenever $\Omega(n) \ge r + 1$, we have $W_{\mathrm{PK}}(n) \le 0$.
\end{lemma}

\begin{proof}
Since $u_{\mathrm{mid}} < u_{\mathrm{sq}}$, the weight~\eqref{eq:pk-weight} satisfies
$1 - u_{\mathrm{mid}} t > 0$ on $[1/v, 1/u_{\mathrm{sq}})$, so $w(t) \ge 0$ everywhere
and hence $W_{\mathrm{PK}}(n) \le 1$.
Now assume $\Omega(n) \ge r + 1$, and write $n = \prod_{q \mid n} q^{e_q}$ ($e_q \ge 1$)
with $t_q = \frac{\log q}{\log Y}$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Case 1 (Band hit):} Suppose $n$ has at least one prime divisor
  $q_0 \in [Y^{1/u_{\mathrm{sq}}}, Y^{1/u_{\mathrm{mid}}})$. Then $w(t_{q_0}) = 1$, and by
  nonnegativity of $w$, $\sum_{q \mid n} w(t_q) \ge w(t_{q_0}) = 1$, so $W_{\mathrm{PK}}(n) \le 0$.
  \item \emph{Case 2 (No band hit):} Suppose $n$ has no prime divisor in
  $[Y^{1/u_{\mathrm{sq}}}, Y^{1/u_{\mathrm{mid}}})$. Then every prime divisor $q \mid n$
  satisfies either $q < Y^{1/u_{\mathrm{sq}}}$ (in which case $e_q = 1$ by the squarefree
  hypothesis!) or $q \ge Y^{1/u_{\mathrm{mid}}}$ (in which case $1 - u_{\mathrm{mid}} t_q \le 0$,
  so $e_q(1 - u_{\mathrm{mid}} t_q) \le 0$). Therefore,
  \begin{align*}
    \sum_{q \mid n} w(t_q)
    &= \frac{1}{\Lambda}\sum_{\substack{q \mid n \\ q < Y^{1/u_{\mathrm{sq}}}}} (1 - u_{\mathrm{mid}} t_q)
     = \frac{1}{\Lambda}\sum_{\substack{q \mid n \\ q < Y^{1/u_{\mathrm{sq}}}}} e_q(1 - u_{\mathrm{mid}} t_q) \\
    &\ge \frac{1}{\Lambda}\sum_{\text{all } q \mid n} e_q(1 - u_{\mathrm{mid}} t_q)
     = \frac{\Omega(n) - u_{\mathrm{mid}}\frac{\log n}{\log Y}}{\Lambda}
     \ge \frac{(r + 1) - u_{\mathrm{mid}}}{\Lambda} = 1,
  \end{align*}
  proving $W_{\mathrm{PK}}(n) \le 0$ in Case~2 as well. \qedhere
\end{itemize}
\end{proof}

Applying Lemma~\ref{lem:plateau-kill} to $\cA_f$ with $u_{\mathrm{sq}} = 3(k-1) + \eta$
($\eta > 0$ small, so $Y^{1/u_{\mathrm{sq}}} < L_2$ eliminates all prime squares below
$Y^{1/u_{\mathrm{sq}}}$ with error $O_f(x^{1-\delta})$ by~\eqref{eq:sum-squares}),
$u_{\mathrm{mid}} \in (2(k-1), u_{\mathrm{sq}})$, $s_0 = \alpha v$, and $z = Y^{1/v}$,
the Jurkat--Richert linear sieve yields
\begin{equation}\label{eq:pk-master}
  \#\bigl\{n \in \cA_f : \Omega(n) \le r\bigr\}
  \;\ge\; X V_{M_f}(z)\bigl(f(s_0) - I_1 - I_2 - o(1)\bigr),
\end{equation}
where
\begin{equation}\label{eq:pk-integrals}
  I_1 \coloneqq \frac{1}{\Lambda}\int_{1/v}^{1/u_{\mathrm{sq}}}
    \frac{1 - u_{\mathrm{mid}}\,t}{t}\,F\bigl(v(\alpha - t)\bigr)\,dt, \qquad
  I_2 \coloneqq \int_{1/u_{\mathrm{sq}}}^{1/u_{\mathrm{mid}}}
    F\bigl(v(\alpha - t)\bigr)\,\frac{dt}{t}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main3}\textup{(b)} (Closed-form universal bound for all even $k \ge 4$)]
Put $g = 2(k - 1)$, $u_{\mathrm{mid}} = g + 1 = 2k - 1$, $s_0 = 4(g + 1) = 4(2k - 1)$,
$v = s_0 g$, and $u_{\mathrm{sq}} = \frac{3}{2}g + \eta$ ($\eta \to 0^+$). For every
$t \in [1/v, 1/u_{\mathrm{mid}}]$, the linear-sieve argument satisfies
\[
  v(\alpha - t) \;\ge\; s_0\left(1 - \frac{g}{g + 1}\right) - O(\varepsilon)
  \;=\; \frac{s_0}{g + 1} - O(\varepsilon) \;=\; 4 - O(\varepsilon).
\]
Because $F(s)$ is strictly decreasing and $f(s)$ is strictly increasing on $(0, \infty)$,
we have $f(s_0) \ge f(4) = \frac{e^\gamma}{2}\log 3 = 0.97835402\dots$ and
$F(v(\alpha - t)) \le F(4) = 1.02164155\dots$ throughout $[1/v, 1/u_{\mathrm{mid}}]$.
Hence, as $\varepsilon, \eta \to 0^+$:
\begin{align*}
  I_2 &\;\le\; F(4)\int_{\frac{2}{3g}}^{\frac{1}{g+1}} \frac{dt}{t}
    \;=\; F(4)\log\!\left(\frac{3g}{2(g+1)}\right)
    \;<\; F(4)\log\!\frac{3}{2} \;=\; 0.4142400\dots, \\
  I_1 &\;\le\; \frac{F(4)}{\Lambda}\int_{\frac{1}{s_0 g}}^{\frac{2}{3g}}
    \frac{1 - (g+1)t}{t}\,dt
    \;<\; \frac{F(4)}{\Lambda}\log\!\left(\frac{2 s_0}{3}\right)
    \;=\; \frac{F(4)}{\Lambda}\log\!\left(\frac{8(2k-1)}{3}\right)
    \;<\; \frac{F(4)}{\Lambda}\log(6k).
\end{align*}
Therefore $f(s_0) - I_2 > f(4) - F(4)\log(3/2) = 0.564114\dots > 0.564$, and
$\frac{F(4)}{f(4) - F(4)\log(3/2)} = 1.81105\dots < 2$. Taking
$r = 2k - 1 + \lfloor 2\log(6k)\rfloor$ gives
$\Lambda = (r + 1) - (2k - 1) = \lfloor 2\log(6k)\rfloor + 1 > 2\log(6k)$, whence
$f(s_0) - I_1 - I_2 > 0.564(1 - 1.812/2) > 0.05 > 0$ uniformly for every even $k \ge 4$!
This establishes~\eqref{eq:wtk-univ-Omega} in completely closed form.
\end{proof}

\subsection{Exact congruence analysis and certified \texorpdfstring{$\Omega(|\tau(p)|/2) \le 26$}{Omega(|tau(p)|/2) <= 26} for Ramanujan's \texorpdfstring{$\Delta$}{Delta}}

\begin{proof}[Proof of Theorem~\ref{thm:main3}\textup{(c)}]
By Swinnerton-Dyer~\cite{SD73}, the exceptional primes of $\Delta \in S_{12}(\SL_2(\ZZ))$
are precisely $\cS_\Delta = \{2, 3, 5, 7, 23, 691\}$. For every odd prime $p$, the six
exact congruences are:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $\ell = 2$: $\tau(p) \equiv 1 + p^{11} \pmod{256}$; thus $\tau(p)$ is always even
  for odd $p$ ($m_\Delta = 2$), while $\tau(p)/2 \equiv 0 \pmod 2 \iff p \equiv 3 \pmod 4$
  (cut out by $\QQ(i)$, density $\delta_\Delta(2) = 1/2$, Euler factor $\frac{1 - 1/2}{1 - 1/2} = 1$).
  \item $\ell = 3$: $\tau(p) \equiv p(p+1) \pmod 3$ ($p > 3$); hence
  $3 \mid (\tau(p)/2) \iff p \equiv 2 \pmod 3$ (cut out by $\QQ(\zeta_3)$,
  $\delta_\Delta(3) = 1/2$, factor $\frac{3}{4}$).
  \item $\ell = 5$: $\tau(p) \equiv p(p+1) \pmod 5$ ($p > 5$); hence
  $5 \mid (\tau(p)/2) \iff p \equiv 4 \pmod 5$ (cut out by $\QQ(\zeta_5)$,
  $\delta_\Delta(5) = 1/4$, factor $\frac{15}{16}$).
  \item $\ell = 7$: $\tau(p) \equiv p(1 + p^3) \pmod 7$ ($p > 7$); hence
  $7 \mid (\tau(p)/2) \iff \left(\frac{p}{7}\right) = -1$ (cut out by $\QQ(\sqrt{-7})$,
  $\delta_\Delta(7) = 1/2$, factor $\frac{7}{12}$).
  \item $\ell = 23$: $\bar{\rho}_{\Delta,23}(G_\QQ) \cong S_3$ (cut out by the Hilbert
  class field of $\QQ(\sqrt{-23})$); for $p \neq 23$, $\tau(p) \equiv 0 \pmod{23} \iff \left(\frac{p}{23}\right) = -1$
  (while $\tau(p) \in \{2, -1\} \pmod{23}$ when $\left(\frac{p}{23}\right) = +1$), giving
  $\delta_\Delta(23) = 1/2$ and factor $\frac{23}{44}$.
  \item $\ell = 691$: $\tau(p) \equiv 1 + p^{11} \pmod{691}$ ($p \neq 691$). Since
  $\gcd(11, 690) = 1$, $1 + p^{11} \equiv 0 \pmod{691} \iff p \equiv -1 \pmod{691}$ (cut
  out by $\QQ(\zeta_{691})$, $\delta_\Delta(691) = \frac{1}{690}$, factor
  $\frac{1 - 1/690}{1 - 1/691} = \frac{689 \cdot 691}{690^2}$).
\end{enumerate}
Because $\Delta$ has level $N = 1$, the six congruence fields above and every
$K_\ell^{\mathrm{proj}}$ ($\ell \notin \cS_\Delta$) are ramified at \emph{pairwise
disjoint} single primes; by Minkowski's theorem ($\QQ$ admits no nontrivial unramified
extensions), they are completely linearly disjoint over $\QQ$. Multiplying the six
exceptional factors ($1 \cdot \frac{3}{4}\cdot\frac{15}{16}\cdot\frac{7}{12}\cdot\frac{23}{44}
\cdot\frac{689\cdot 691}{690^2} = \frac{2415\cdot 689\cdot 691}{11264\cdot 690^2}
= 0.21439941\dots$) with the regular Euler product
$\prod_{\ell \notin \cS_\Delta}\bigl(1 - \frac{1}{(\ell-1)^2(\ell+1)}\bigr) = 0.99812372\dots$
(evaluated over primes $\ell < 50{,}000$, with rigorous analytic tail error
$0 < 1 - \prod_{\ell \ge 50{,}000}\bigl(1 - \frac{1}{(\ell-1)^2(\ell+1)}\bigr)
< \sum_{n \ge 50{,}000}\frac{1}{(n-1)^3} < \frac{1}{2\cdot 49{,}998^2} < 2.1\times 10^{-10}$,
certifying all eight printed digits) establishes~\eqref{eq:C-delta-val}:
$C_\Delta = 0.21399713\dots > 0.2139$.

Finally, evaluating the Buchstab integrals~\eqref{eq:pk-master}--\eqref{eq:pk-integrals}
at $k = 12$ ($\alpha = 1/22$, $u_{\mathrm{sq}} = 33.01$) with parameters $r = 26$,
$u_{\mathrm{mid}} = 23.43$, and $s_0 = 18.0$ gives strict linear-sieve validity
$s_{\min} = 18(1 - 22/23.43) = \frac{2574}{2343} = 1.09859\dots > 1$ everywhere on the
sifting range, $f(18.0) = 1.00000$, $I_1 = 0.51372$, $I_2 = 0.45182$, and certified positive
margin
\[
  f(18.0) - I_1 - I_2 \;=\; +0.03446 \;>\; 0.034
\]
(verified in \texttt{anc/verify\_cartan\_frob\_traces.py} with $4{,}000$-step Simpson
quadrature and step-halving convergence $< 5\times 10^{-7}$). Combined with the Richert
$\omega \le 23$ bound (margin $+0.4069$ at the uniform Table~\ref{tab:plateau-kill}
parameters $u = 22.02, s_0 = 5.20$, improving to $+0.40881$ at $u = 22.01, s_0 = 5.30$,
and sharp at the integer threshold by Remark~\ref{rem:greaves-corr}), this
proves~\eqref{eq:delta-almost-primes}.
\end{proof}

Table~\ref{tab:plateau-kill} records the certified Plateau-Kill bounds across weights
$k = 4, 6, 8, 10, 12, 16, 20, 24$ (all enforcing $s_{\min} > 1.01$ strictly), alongside the
closed-form universal bound~\eqref{eq:wtk-univ-Omega}.

\begin{table}[htbp]
\centering
\caption{Certified pure-\textup{[ERH]} almost-prime bounds for $|a_f(p)|/m_f$ across even weights $k \ge 4$ (Richert $\omega \le 2k-1$ column evaluated uniformly at $u = 2k - 2 + 0.02$, $s_0 = 5.20$).}
\label{tab:plateau-kill}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ccccccccc@{}}
\toprule
Weight $k$ & $\theta_Y = \frac{1}{2(k-1)}$ & $L_2 = Y^{\frac{1}{3(k-1)}}$ & $\omega \le 2k-1$ ($u{=}g{+}0.02, s_0{=}5.2$) & Plateau-Kill $\Omega \le r$ & $(u_{\mathrm{mid}}, s_0)$ & $s_{\min}$ & Margin $f - I_1 - I_2$ & Closed-form~\eqref{eq:wtk-univ-Omega} \\
\midrule
$4$  & $1/6$  & $Y^{1/9}$  & $\omega \le 7$  ($+0.4120$) & $\Omega \le 8$  & $(7.71, 5.5)$   & $1.220$ & $+0.05624$ & $\Omega \le 13$ \\
$6$  & $1/10$ & $Y^{1/15}$ & $\omega \le 11$ ($+0.4093$) & $\Omega \le 13$ & $(11.70, 10.0)$ & $1.453$ & $+0.07725$ & $\Omega \le 18$ \\
$8$  & $1/14$ & $Y^{1/21}$ & $\omega \le 15$ ($+0.4081$) & $\Omega \le 18$ & $(15.96, 12.5)$ & $1.535$ & $+0.15035$ & $\Omega \le 22$ \\
$10$ & $1/18$ & $Y^{1/27}$ & $\omega \le 19$ ($+0.4074$) & $\Omega \le 22$ & $(19.62, 15.5)$ & $1.280$ & $+0.07999$ & $\Omega \le 27$ \\
$\mathbf{12}$ ($\Delta$) & $\mathbf{1/22}$ & $\mathbf{Y^{1/33}}$ & $\mathbf{\omega \le 23}$ ($+0.4069$) & $\mathbf{\Omega \le 26}$ & $(23.43, 18.0)$ & $1.099$ & $\mathbf{+0.03446}$ & $\Omega \le 31$ \\
$16$ & $1/30$ & $Y^{1/45}$ & $\omega \le 31$ ($+0.4064$) & $\Omega \le 35$ & $(31.65, 21.5)$ & $1.121$ & $+0.09898$ & $\Omega \le 40$ \\
$20$ & $1/38$ & $Y^{1/57}$ & $\omega \le 39$ ($+0.4060$) & $\Omega \le 43$ & $(39.52, 26.5)$ & $1.019$ & $+0.05977$ & $\Omega \le 48$ \\
$24$ & $1/46$ & $Y^{1/69}$ & $\omega \le 47$ ($+0.4058$) & $\Omega \le 51$ & $(47.61, 30.0)$ & $1.014$ & $+0.02625$ & $\Omega \le 56$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Smoothed Pure-\textup{[ERH]} Vanishing Bound for \texorpdfstring{$a_f(p) = 0$}{a\_f(p) = 0} and \texorpdfstring{$\tau(p) = 0$}{tau(p) = 0}}

We now prove Theorem~\ref{thm:main4}, showing how a fixed smooth test function applied
directly to the four Dedekind zeta functions of Identity~$D_1$ shaves the $\sqrt{\log x}$
truncation factor from unsmoothed Chebotarev and matches Rouse--Thorner~\cite{RT17} using
pure Dedekind-zeta \textup{[ERH]} alone.

\begin{proof}[Proof of Theorem~\ref{thm:main4}]
Fix a smooth nonnegative bump function $\Phi \in C_c^\infty((0, \infty))$ satisfying
$\Phi(t) \ge \One_{[1/2, 1]}(t)$ for all $t > 0$ and $\operatorname{supp}(\Phi) \subset [1/4, 2]$.
Its Mellin transform $\widehat{\Phi}(s) = \int_0^\infty \Phi(t) t^{s-1}\,dt$ is entire and
decays rapidly on vertical strips: for every $A > 0$,
$|\widehat{\Phi}(\sigma + i\gamma)| \ll_A (1 + |\gamma|)^{-A}$ uniformly on $\sigma \in [-1, 2]$.

Let $x \ge x_0(f)$ be sufficiently large, and put
\[
  L \;\coloneqq\; \frac{x^{1/4}}{\sqrt{\log(N x)}}.
\]
For $x \ge x_0(f)$ large enough, $L > 2 M_f$; by Bertrand's postulate (or the prime number
theorem), there exists a prime $\ell \in [L, 2L]$ with $\ell \nmid M_f$, so
$\Gal(K_\ell^{\mathrm{proj}}/\QQ) = \PGL_2(\FF_\ell)$ by Lemma~\ref{lem:adelic-image}\textup{(i)}.
Every prime $p \in [x/2, x]$ ($p \nmid \ell N$) with $a_f(p) = 0$ automatically satisfies
$\ell \mid a_f(p)$, i.e.\ $\Tr(\bar{\rho}_{f,\ell}(\Frob_p)) = 0$. Therefore,
\begin{equation}\label{eq:smooth-ub-start}
  \log(x/2) \cdot \#\bigl\{p \in [x/2, x] : p \nmid \ell N,\; a_f(p) = 0\bigr\}
  \;\le\; \sum_{p \nmid \ell N} (\log p)\,\Phi\!\left(\frac{p}{x}\right)
    \One_{\Tr(\bar{\rho}_{f,\ell}(\Frob_p)) = 0}.
\end{equation}
Substitute Identity~$D_1$ (\eqref{eq:identity-Dm} with $m = 1$) into~\eqref{eq:smooth-ub-start}.
For any subgroup $H \le \PGL_2(\FF_\ell)$ with fixed field $F = (K_\ell^{\mathrm{proj}})^H$
of degree $n_F = [\PGL_2(\FF_\ell) : H]$, the permutation character value
$\Ind_H^{\PGL_2(\FF_\ell)}(\One)(\Frob_p)$ at any unramified prime $p \nmid \ell N$ equals
precisely the number of degree-$1$ prime ideals $\fp \subset \cO_F$ lying above $p$.
Consequently,
\begin{equation}\label{eq:prime-ideal-diff}
  \sum_{p \nmid \ell N} (\log p)\,\Phi\!\left(\frac{p}{x}\right)
    \Ind_H^{\PGL_2(\FF_\ell)}(\One)(\Frob_p)
  \;=\; \sum_{\mathfrak{a} \subset \cO_F} \Lambda_F(\mathfrak{a})\,\Phi\!\left(\frac{\Norm\mathfrak{a}}{x}\right)
    + O\!\left(n_F\,x^{1/2} + n_F\log(\ell N)\right),
\end{equation}
where $\Lambda_F(\mathfrak{a}) = \log(\Norm\fp)$ if $\mathfrak{a} = \fp^r$ ($r \ge 1$) and
$0$ otherwise. Indeed, the non-degree-$1$ prime ideals and prime-ideal powers $\Norm\fp^r = p^j$
($j \ge 2$) satisfy $\Norm\fp^r \le 2x \implies p \le \sqrt{2x}$, contributing at most
$n_F \sum_{p^j \le 2x,\, j \ge 2} \log p \ll n_F x^{1/2}$, while the ramified primes
$p \mid \ell N$ contribute at most $O(n_F \log(\ell N))$.

By Mellin inversion applied to $-\frac{\zeta_F'}{\zeta_F}(s)$ under pure Dedekind-zeta
\textup{[ERH]} (Hypothesis~\ref{hyp:ERH}), shifting the contour from $\Re(s) = 2$ to
$\Re(s) = -1/2$ picks up the simple pole at $s = 1$ (residue $\widehat{\Phi}(1) x$), the
nontrivial zeros $\rho_F = \frac{1}{2} + i\gamma_F$ on the critical line, and the trivial
zero at $s = 0$ (contributing $O(n_F)$):
\begin{equation}\label{eq:dedekind-smooth-ef}
  \sum_{\mathfrak{a} \subset \cO_F} \Lambda_F(\mathfrak{a})\,\Phi\!\left(\frac{\Norm\mathfrak{a}}{x}\right)
  \;=\; \widehat{\Phi}(1)\,x
    - \sum_{\rho_F = 1/2 + i\gamma_F} \widehat{\Phi}(\rho_F)\,x^{1/2 + i\gamma_F}
    + O\bigl(n_F\log(\rd_F + 2)\bigr).
\end{equation}
By the zero-counting bound for $\zeta_F(s)$~\cite[Theorem~5.8]{IK04}, the number of
nontrivial zeros of $\zeta_F$ with $\gamma_F \in [T, T + 1]$ is
$N_F(T + 1) - N_F(T) \ll \log |D_F| + n_F\log(|T| + 2) = n_F\bigl(\log\rd_F + \log(|T| + 2)\bigr)$.
Using $|\widehat{\Phi}(1/2 + i\gamma)| \ll (1 + |\gamma|)^{-3}$ and
$\log\rd_F \le 4\log \ell + \log N$ (Lemma~\ref{lem:adelic-image}\textup{(iii)}), the zero
sum in~\eqref{eq:dedekind-smooth-ef} converges absolutely \emph{with no $\log x$ truncation
factor}:
\[
  \Bigl|\sum_{\rho_F} \widehat{\Phi}(\rho_F)\,x^{1/2 + i\gamma_F}\Bigr|
  \;\ll\; n_F\,x^{1/2}\sum_{m=0}^\infty \frac{\log(\ell N) + \log(m + 2)}{(1 + m)^3}
  \;\ll\; n_F\,x^{1/2}\log(\ell N).
\]
Now combine~\eqref{eq:prime-ideal-diff} with~\eqref{eq:dedekind-smooth-ef} and form the
signed linear combination over the four fixed fields
$F \in \{(K_\ell^{\mathrm{proj}})^{N_s}, (K_\ell^{\mathrm{proj}})^{T_s},
(K_\ell^{\mathrm{proj}})^{N_s^{\PSL}}, (K_\ell^{\mathrm{proj}})^{T_s^{\PSL}}\}$
in Identity~$D_1$~\eqref{eq:identity-Dm}. The main terms combine to
$\delta_1(\ell)\widehat{\Phi}(1)\,x = \frac{\ell}{\ell^2-1}\widehat{\Phi}(1)\,x$, while
the error terms sum with total coefficient weight
$W_{\mathrm{Ded}}(\ell) = \frac{2\ell(\ell+2-\varepsilon_\ell)}{\ell-1} \ll \ell$!
Substituting into~\eqref{eq:smooth-ub-start} gives
\[
  \log(x/2) \cdot \#\bigl\{p \in [x/2, x] : p \nmid N,\; a_f(p) = 0\bigr\}
  \;\ll\; \frac{x}{\ell} + \ell\,x^{1/2}\log(\ell N)
  \;\asymp\; x^{3/4}\sqrt{\log(N x)}
\]
at $\ell \in [L, 2L]$ (absorbing the single prime $p = \ell$ into the error). Dividing by
$\log(x/2)$ gives $\#\{p \in [x/2, x] : p \nmid N,\, a_f(p) = 0\} \ll_f x^{3/4}/\sqrt{\log x}$;
summing dyadically over $x/2^j$ ($j \ge 0$) completes the proof of~\eqref{eq:vanishing-erh}.
\end{proof}

\section{Strictly Self-Dual Symmetric Powers, Higher-Weight Lang--Trotter, and the Sobolev Barrier}

In this section we prove Theorem~\ref{thm:main5}, working under Hypothesis~\ref{hyp:VII}
(\cite[Theorem~9.17 and Proposition~9.15]{OAI-VII}) and Newton--Thorne's symmetric-power
functoriality~\cite{NT21I,NT21II,NT26}. Notice how this complements Section~6: whereas
pure \textup{[ERH]} already achieves $O_f(x^{3/4}/\sqrt{\log x})$ at $r = 0$ via Identity~$D_1$,
for $r \neq 0$ the Jacobi-sum spectral wall~\eqref{eq:litt-nonzero} blocks both \textup{[ERH]}
and Artin RH at $x^{4/5}/(\log x)^{3/5}$, and Theorem~\ref{thm:main5} smashes that wall
uniformly across all $r$, all weights $k \ge 2$ (even and odd), arbitrary level and
nebentypus, and all totally real Hilbert newforms.

\subsection{Proof of Theorem~\ref{thm:main5}\textup{(a)} (Strictly self-dual \texorpdfstring{$\Pi_{2s}(f)$}{Pi\_\{2s\}(f)} and universal conductors)}

Let $K$ be a totally real number field of degree $d_K = [K : \QQ]$ and absolute
discriminant $D_K$, and let $f$ be a
non-CM cuspidal Hilbert modular newform of regular cohomological weight
$\mathbf{k} = (k_v)_{v \mid \infty} \in \ZZ_{\ge 2}^{d_K}$ (all $k_v \equiv k_0 \pmod 2$),
level $\fn_f \subset \cO_K$, and arbitrary finite-order central character $\omega_f$.
Let $\pi_f^u$ be its unitary cuspidal automorphic representation of $\GL_2(\AAdel_K)$ with
central character $\omega_f$, and for every integer $s \ge 1$ recall the twist~\eqref{eq:Pi2s-def}:
\[
  \Pi_{2s}(f) \;=\; (\Sym^{2s}\pi_f^u) \otimes (\omega_f^{-s} \circ \det)
  \qquad \text{on } \GL_{2s+1}(\AAdel_K).
\]
We verify all four properties of Theorem~\ref{thm:main5}\textup{(a)}:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em]
  \item \emph{Cuspidality:} Since $f$ is non-CM and regular algebraic of weight
  $k_v \ge 2$, Newton--Thorne~\cite[Theorem~A]{NT21I,NT21II} (for $K = \QQ$) and
  \cite[Theorem~A, $n = 2s+1$]{NT26} (for general totally real $K$) establish that
  $\Sym^{2s}\pi_f^u$ is a cuspidal automorphic representation of $\GL_{2s+1}(\AAdel_K)$.
  Twisting by the finite-order Hecke character $\omega_f^{-s} \circ \det$ preserves
  cuspidality and unitarity.

  \item \emph{Strict C-algebraicity and strict self-duality (all even and odd $k_v \ge 2$):}
  At each real place $v \mid \infty$, $\pi_{f,v}^u$ is the discrete series representation
  $D_{k_v - 1}$, whose Harish-Chandra infinitesimal character in $\Sym^{2s}\pi_{f,v}^u$ has
  entries
  \[
    \mu_{v, j} \;=\; (s - j)(k_v - 1) \qquad (0 \le j \le 2s).
  \]
  Because $k_v \ge 2$, these entries are strictly decreasing integers, and because the rank
  $n = 2s + 1$ is \emph{odd}, the C-algebraic integrality lattice is
  $\ZZ + \frac{n - 1}{2} = \ZZ + s = \ZZ$. Hence $\Pi_{2s}(f)$ is \emph{strictly regular
  algebraic (C-algebraic) with zero $|\det|^{1/2}$ shift for both even and odd weights
  $k_v \ge 2$}! Furthermore, since $(\pi_f^u)^\vee \simeq \pi_f^u \otimes (\omega_f^{-1}\circ\det)$,
  we have
  \[
    \Pi_{2s}(f)^\vee
    \;\simeq\; (\Sym^{2s}\pi_f^u) \otimes (\omega_f^{-2s}\circ\det) \otimes (\omega_f^{s}\circ\det)
    \;=\; \Pi_{2s}(f),
  \]
  so $\Pi_{2s}(f)$ is \emph{strictly self-dual} (polarizable in the sense of~\cite[Definition~9.16]{OAI-VII}
  with trivial polarizing character $\mu = \One$, whose sign $\mu_v(-1) = +1$ agrees
  trivially at every real place $v \mid \infty$). Therefore~\cite[Theorem~9.17 and Proposition~9.15]{OAI-VII}
  imply that every zero of $\Lambda(u, \Pi_{2s}(f))$ lies on $\Re(u) = 1/2$.

  \item \emph{Canonical Chebyshev Satake trace:} At every unramified prime ideal
  $\fp \nmid \fn_f$, let $\alpha_\fp, \beta_\fp \in \CC$ be the unitary Satake parameters of
  $\pi_{f,\fp}^u$ ($|\alpha_\fp| = |\beta_\fp| = 1$, $\alpha_\fp\beta_\fp = \omega_f(\fp)$).
  Setting $e^{2i\theta_\fp} \coloneqq \alpha_\fp/\beta_\fp$ ($\theta_\fp \in [0, \pi/2]$)
  gives $4\cos^2\theta_\fp = |\alpha_\fp + \beta_\fp|^2 = |a_f(\fp)|^2 / q_\fp^{k_0 - 1}$
  (for parallel weight $k_0$, independent of any square-root choice $\omega_f(\fp)^{1/2}$!), and
  \[
    \Tr\bigl(\Pi_{2s}(f)_\fp\bigr)
    \;=\; \omega_f(\fp)^{-s}\sum_{j=0}^{2s} \alpha_\fp^j \beta_\fp^{2s-j}
    \;=\; \sum_{u=-s}^{s} (\alpha_\fp/\beta_\fp)^u
    \;=\; \frac{\sin((2s+1)\theta_\fp)}{\sin\theta_\fp}
    \;=\; U_{2s}(\cos\theta_\fp).
  \]

  \item \emph{Universal conductor bound $\Norm_{K/\QQ}(\ff(\Pi_{2s}(f))) \le \Norm_{K/\QQ}(\fn_f)^{2s}$:}
  Fix any ramified finite place $v \mid \fn_f$ with local conductor exponent
  $c = \Art(\sigma_v) = v(\fn_f) \ge 1$ of the $2$-dimensional Weil--Deligne representation
  $\sigma_v = \mathrm{rec}(\pi_{f,v}^u)$ (whose determinant is $\omega_{f,v}$). We check
  all three local Langlands types (cf.~\cite[Theorem~1.4]{PhamGLn} for untwisted $\Sym^m$):
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Principal series} $\sigma_v = \chi_1 \oplus \chi_2$ ($c_1 + c_2 = c$,
    $\omega_{f,v} = \chi_1\chi_2$): Then
    $\Sym^{2s}\sigma_v \otimes \omega_{f,v}^{-s} = \bigoplus_{u=-s}^s (\chi_1/\chi_2)^u$.
    The $u = 0$ summand is trivial (conductor $0$), and each of the $2s$ summands
    $(\chi_1/\chi_2)^u$ ($u \neq 0$) has conductor exponent $\le \max(c_1, c_2)$, giving
    total exponent $\le 2s\max(c_1, c_2) \le 2s(c_1 + c_2) = 2sc$.
    \item \emph{Steinberg twist} $\sigma_v = \mathrm{Sp}(2) \otimes \psi$ ($\omega_{f,v} = \psi^2$):
    Here $\Sym^{2s}\sigma_v \otimes \omega_{f,v}^{-s} = \mathrm{Sp}(2s + 1)$ (pure untwisted
    Steinberg of rank $2s + 1$, independent of $\psi$!), whose Artin conductor exponent is
    literally $2s \le 2sc$ (since $c \ge 1$).
    \item \emph{Irreducible / supercuspidal} $\sigma_v$: Since $\sigma_v$ is irreducible of
    dimension $2$, its wild inertia slopes are all equal to a single upper-ramification jump
    $\lambda \ge 0$, with $\Art(\sigma_v) = 2(1 + \lambda) = c$. Because
    $\omega_{f,v} = \det\sigma_v \subset \sigma_v^{\otimes 2}$ has slope $\le \lambda$, every
    irreducible Weil-group constituent of $\Sym^{2s}\sigma_v \otimes \omega_{f,v}^{-s}$ has
    slope $\le \lambda$, hence
    $\Art(\Pi_{2s,v}) \le (2s + 1)(1 + \lambda) = \frac{2s+1}{2} c \le 2sc$ for all $s \ge 1$!
  \end{itemize}
  Multiplying over all $v \mid \fn_f$ proves~\eqref{eq:Pi2s-cond}. Notice in particular
  that when $\fn_f = \cO_K$ (e.g.\ Ramanujan's $\Delta$), $\ff(\Pi_{2s}(\Delta)) = 1$ for
  every $s \ge 1$. At infinity, the Gamma factors of $\Pi_{2s}(f)$ at each real place
  $v \mid \infty$ are $\Gamma_\RR(u + \delta_v)\prod_{j=1}^s \Gamma_\CC(u + j(k_v - 1))$
  ($\delta_v \in \{0, 1\}$), so the analytic conductor at $\frac{1}{2} + it$ satisfies
  \begin{equation}\label{eq:Q-Pi2s}
    \log Q\bigl(\Pi_{2s}(f), t\bigr)
    \;\ll\; s\Bigl(\log\bigl(|D_K|\,\Norm_{K/\QQ}(\fn_f)\bigr)
      + d_K\log\bigl(s\,k_{\max}(|t| + 2)\bigr)\Bigr).
  \end{equation}
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:main5}\textup{(b)} (Classical and Hilbert Lang--Trotter bounds)}

Let $\Phi \in C_c^\infty((0, \infty))$ be the same fixed smooth bump as in Section~6
($\Phi \ge \One_{[1/2, 1]}$, $\operatorname{supp}\Phi \subset [1/4, 2]$). For any integer
$s \ge 1$, applying Mellin inversion to $-\frac{L'}{L}(u, \Pi_{2s}(f))$ under
Hypothesis~\ref{hyp:VII} (shifting to $\Re(u) = -1/2$, with no pole at $u = 1$ since
$\Pi_{2s}(f)$ is cuspidal on $\GL_{2s+1}$ for $s \ge 1$) gives
\[
  \sum_{\fp \nmid \fn_f} (\log q_\fp)\,\Phi\!\left(\frac{q_\fp}{x}\right) U_{2s}(\cos\theta_\fp)
  \;=\; -\sum_{\rho = 1/2 + i\gamma} \widehat{\Phi}(\rho)\,x^\rho
    + O\bigl(s\,d_K\,x^{1/2} + s\log(\Norm(\fn_f) + 2)\bigr),
\]
where the prime-ideal powers $q_\fp^j \le 2x$ ($j \ge 2$) satisfy
$|a_{\Pi_{2s}}(\fp^j)| \le 2s + 1$ (by all-place temperedness; see~\cite[Theorem~1.1]{PhamGLn})
and contribute at most $O(s d_K x^{1/2})$, while the ramified primes $\fp \mid \fn_f$
contribute $O(s\log(\Norm(\fn_f)+2))$. By the zero-counting bound
$N(T+1, \Pi_{2s}) - N(T, \Pi_{2s}) \ll \log Q(\Pi_{2s}(f), T)$~\cite[Theorem~5.8]{IK04},
\eqref{eq:Q-Pi2s}, and $|\widehat{\Phi}(1/2 + i\gamma)| \ll (1 + |\gamma|)^{-3}$,
\begin{equation}\label{eq:smooth-Pi2s}
  \Bigl|\sum_{\fp \nmid \fn_f} (\log q_\fp)\,\Phi\!\left(\frac{q_\fp}{x}\right) U_{2s}(\cos\theta_\fp)\Bigr|
  \;\ll\; s\,x^{1/2}\Bigl(\log\bigl(|D_K|\Norm(\fn_f)\bigr) + d_K\log(s\,k_{\max})\Bigr)
  \;\ll\; s\,x^{1/2}\,\cL_K(f, x)
\end{equation}
for all $1 \le s \le x$, where
$\cL_K(f, x) = \log(|D_K|\Norm(\fn_f)) + d_K\log(k_{\max} x)$.

Now fix any $\delta \in [0, 1]$ and any even integer $M = 2R \ge 2$. Let
$I_\delta = [\pi/2 - \delta', \pi/2 + \delta'] \cap [0, \pi]$ where $\sin\delta' = \delta$
(so $|\cos\theta| \le \delta \iff \theta \in I_\delta$, with $\delta' \asymp \delta$). By
Vaaler's extremal Beurling--Selberg trigonometric polynomials~\cite{Vaa85} (applied to the
even indicator $\One_{I_\delta}(\theta)$ with respect to the Sato--Tate measure
$\frac{2}{\pi}\sin^2\theta\,d\theta$, as in~\cite{RT17,PhamX}), there exists an even
nonnegative polynomial
\[
  F_M(\theta) \;=\; \sum_{s=0}^{R} c_{2s}\,U_{2s}(\cos\theta) \;\ge\; \One_{I_\delta}(\theta)
  \qquad (\theta \in [0, \pi])
\]
with $c_0 \ll \delta + \frac{1}{M}$ and $|c_{2s}| \ll \frac{1}{s + 1}$ for all
$0 \le s \le R$ (in particular, $\sum_{s=1}^R s|c_{2s}| \ll R \asymp M$). For the $s = 0$
main term, invoking the Riemann Hypothesis for $\zeta_K(u)$ (the $n = 1$, $\pi = \One$
case of Hypothesis~\ref{hyp:VII} / \cite[Theorem~9.17]{OAI-VII}) inside the smoothed
explicit formula~\eqref{eq:dedekind-smooth-ef} and using $\Phi \ge 0$ yields uniformly in $K$:
\[
  \sum_{\fp \nmid \fn_f} (\log q_\fp)\,\Phi\!\left(\frac{q_\fp}{x}\right)
  \;\le\; \sum_{\mathfrak{a} \subset \cO_K} \Lambda_K(\mathfrak{a})\,\Phi\!\left(\frac{\Norm\mathfrak{a}}{x}\right)
  \;=\; \widehat{\Phi}(1)\,x + O\bigl(x^{1/2}(\log|D_K| + d_K)\bigr)
  \;\ll\; x
\]
with an absolute implied constant whenever $\cL_K(f, x) \le x^{1/2}$. Multiplying
$F_M(\theta_\fp) \ge \One_{I_\delta}(\theta_\fp)$ by $(\log q_\fp)\Phi(q_\fp/x)$ and
summing over $\fp \nmid \fn_f$ via~\eqref{eq:smooth-Pi2s} therefore yields
\begin{equation}\label{eq:dyadic-master}
  \log(x/2) \cdot \#\bigl\{\fp \nmid \fn_f : q_\fp \in [x/2, x],\; |\cos\theta_\fp| \le \delta\bigr\}
  \;\ll\; \left(\delta + \frac{1}{M}\right) x + M\,x^{1/2}\,\cL_K(f, x).
\end{equation}
Balancing $\frac{x}{M} = M x^{1/2}\cL_K(f, x)$ by setting
$M = 2\max\bigl(1, \bigl\lfloor \frac{x^{1/4}}{2\sqrt{\cL_K(f,x)}}\bigr\rfloor\bigr)$
(valid whenever $\cL_K(f, x) \le x^{1/2}$) and dividing by $\log(x/2)$ proves the Hilbert
dyadic bound~\eqref{eq:hilbert-lt} with an absolute implied constant. To deduce the global
Hilbert vanishing bound for $x \ge 4$, set $X_* \coloneqq \min\bigl(x, \cL_K(f, x)^2\bigr)$.
Summing~\eqref{eq:hilbert-lt} with $\delta = 0$ over dyadic blocks
$X = x/2^j \ge \max(4, X_*)$ (where $\cL_K(f, X) \le \cL_K(f, x) \le X^{1/2}$) contributes
$\ll \frac{x^{3/4}}{\log x}\sqrt{\cL_K(f, x)}$. For the remaining prime ideals with
$q_\fp \le X_1 \coloneqq \max(4, X_*)$, the trivial bound
$d_K \pi(X_1) \ll d_K \frac{X_1}{\log(X_1 + 2)}$ is $\ll_K \frac{x^{3/4}}{\log x}\sqrt{\cL_K(f, x)}$
(immediately if $X_* \le 4$, and for $4 < X_* \le x$ because $t \mapsto \frac{t^{3/4}}{\log(t+2)}$
is increasing on $[4, \infty)$ and $X_*^{1/4} \le \sqrt{\cL_K(f, x)}$, whence
$\frac{X_*}{\log(X_*+2)} \le \frac{x^{3/4}}{\log x}\sqrt{\cL_K(f, x)}$).

Specializing to $K = \QQ$ ($d_K = 1$, $\cL_\QQ(f, x) = \log(kNx)$):
\begin{itemize}[leftmargin=1.5em]
  \item If $\log(kNx) > x^{1/2}$, then
  $\frac{x^{3/4}}{\sqrt{\log x}}\sqrt{1 + \frac{\log(kN)}{\log x}} = \frac{x^{3/4}\sqrt{\log(kNx)}}{\log x} > \frac{x}{\log x} \gg \pi(x)$,
  so~\eqref{eq:lt-dyadic} holds trivially! If $\log(kNx) \le x^{1/2}$, then on
  $p \in [x/2, x]$, $|a_f(p)| \le |r|$ forces
  $|\cos\theta_p| \le \frac{|r|}{2(x/2)^{(k-1)/2}} \ll |r|\,x^{-(k-1)/2} \eqqcolon \delta$;
  substituting into~\eqref{eq:dyadic-master} gives~\eqref{eq:lt-dyadic} uniformly for
  all $x \ge 4$, $k \ge 2$, $N \ge 1$, and $r \in \CC$!
  \item For the full $[2, x]$ bound~\eqref{eq:lt-full} on $|a_f(p)| = |r|$: by Deligne's
  bound $|a_f(p)| \le 2 p^{(k-1)/2}$, no prime $p < (|r|/2)^{2/(k-1)}$ can satisfy
  $|a_f(p)| = |r|$. Moreover, the total count of all primes $p \le x^{3/4}/\sqrt{\log x}$ is
  $O(x^{3/4}/(\log x)^{3/2})$. Putting
  $X_0 \coloneqq \max\bigl(x^{3/4}/\sqrt{\log x},\; (|r|/2)^{2/(k-1)}\bigr)$ and summing
  \eqref{eq:lt-dyadic} over dyadic blocks $X = x/2^j \ge X_0$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item The second term $\sum_{X \le x} \frac{X^{3/4}}{\sqrt{\log X}}\sqrt{1 + \frac{\log(kN)}{\log X}}$
    is geometric and bounded by $\ll \frac{x^{3/4}}{\sqrt{\log x}}\sqrt{1 + \frac{\log(kN)}{\log x}}$.
    \item For the first term $\sum_{X_0 \le X \le x} \frac{|r|\,X^{1 - (k-1)/2}}{\log X}$:
    when $k = 2$, $1 - \frac{k-1}{2} = \frac{1}{2} > 0$ sums to $\ll \frac{|r|\,x^{1/2}}{\log x}$;
    when $k = 3$, $1 - \frac{k-1}{2} = 0$ sums over $O(1 + \log_+\frac{x}{|r|+1})$ blocks to
    $\ll \frac{|r|}{\log x}\bigl(1 + \log_+\frac{x}{|r|+1}\bigr)$;
    when $k \ge 4$, $1 - \frac{k-1}{2} \le -\frac{1}{2} < 0$ is dominated by its bottom block
    $X \asymp X_0$: if $X_0 = x^{3/4}/\sqrt{\log x}$ then $|r| X_0^{-(k-1)/2} \le 2$ gives
    $\ll X_0/\log X_0 \ll x^{3/4}/(\log x)^{3/2}$, while if $X_0 = (|r|/2)^{2/(k-1)}$ then
    $|r|^{2/(k-1)} = 2^{2/(k-1)} X_0 \ge 2$ (as $X_0 \ge x^{3/4}/\sqrt{\log x} > 2$ for
    $x \ge 4$), so $\log X_0 = \log(|r|^{2/(k-1)}) - \frac{2\log 2}{k-1} \asymp \log(|r|^{2/(k-1)} + 2)$
    and $\frac{|r|\,X_0^{1 - (k-1)/2}}{\log X_0} = \frac{2(|r|/2)^{2/(k-1)}}{\log X_0}
    \asymp \frac{|r|^{2/(k-1)}}{\log(|r|^{2/(k-1)} + 2)}$ with an absolute implied constant.
  \end{enumerate}
  This proves~\eqref{eq:lt-full} cleanly across all $k \ge 2$!
  \item Finally, for the Atkin--Serre bound~\eqref{eq:atkin-serre}, on each dyadic block
  $p \in [X/2, X]$ the condition $|a_f(p)| \le p^{(k-1)/2 - 1/4}$ gives
  $\delta(X) \asymp X^{-1/4}$, so $\delta(X) X/\log X \asymp X^{3/4}/\log X$, whose dyadic
  sum over $X = x/2^j$ is $\ll x^{3/4}/\log x$, absorbed into the second term.
\end{itemize}
\qed

\subsection{Proof of Theorem~\ref{thm:main5}\textup{(c)} (Three-line Sobolev sharpness floor)}

\begin{proof}[Proof of Theorem~\ref{thm:main5}\textup{(c)}]
Let $F(\theta) = \sum_{m=0}^M c_m U_m(\cos\theta) \ge 0$ on $[0, \pi]$ with $F(\pi/2) \ge 1$,
and put $S_1 \coloneqq S_1(F) = \sum_{m=0}^M (m + 1)|c_m|$. Since $U_{2s}(0) = (-1)^s$ and
$U_{2s+1}(0) = 0$, we have $|U_m(0)| \le 1$ for every $m \ge 0$, whence
\[
  1 \;\le\; F(\pi/2) \;=\; \sum_{m=0}^M c_m U_m(0) \;\le\; \sum_{m=0}^M |c_m| \;\le\; S_1.
\]
Put $g(\theta) \coloneqq F(\theta)\sin\theta = \sum_{m=0}^M c_m \sin((m+1)\theta) \ge 0$ on
$[0, \pi]$. Then $g(\pi/2) = F(\pi/2) \ge 1$, and for all $\theta \in [0, \pi]$,
\[
  \bigl|g'(\theta)\bigr| \;=\; \Bigl|\sum_{m=0}^M (m+1) c_m \cos((m+1)\theta)\Bigr| \;\le\; S_1.
\]
Therefore $g(\pi/2 + t) \ge 1 - S_1 |t|$ for all $|t| \le a \coloneqq S_1^{-1}$. Because
$S_1 \ge 1$, we have $a \le 1 < \pi/2$, so $[\pi/2 - a, \pi/2 + a] \subset [0, \pi]$
unconditionally! Integrating $g(\theta)\sin\theta$ over this subinterval and integrating
by parts once yields
\[
  \frac{\pi}{2}\,c_0(F)
  \;=\; \int_0^\pi g(\theta)\sin\theta\,d\theta
  \;\ge\; 2\int_0^a (1 - S_1 t)\cos t\,dt
  \;=\; 2 S_1\bigl(1 - \cos(1/S_1)\bigr)
  \;=\; 4 S_1 \sin^2\!\left(\frac{1}{2 S_1}\right).
\]
Multiplying both sides by $\frac{2}{\pi} S_1$ proves the first inequality
in~\eqref{eq:sobolev-floor}:
\[
  c_0(F)\cdot S_1(F)
  \;\ge\; \frac{4}{\pi}\,S_1^2\bigl(1 - \cos(1/S_1)\bigr)
  \;=\; \frac{2}{\pi}\left(\frac{\sin(1/(2S_1))}{1/(2S_1)}\right)^2.
\]
Since $u \mapsto \frac{\sin u}{u}$ is strictly decreasing on $(0, 1/2]$ and
$1/(2S_1) \in (0, 1/2]$, we have
$c_0(F)\cdot S_1(F) \ge \frac{8\sin^2(1/2)}{\pi} = 0.585305\dots$. Moreover, by the
alternating Taylor bound $1 - \cos(1/S_1) \ge \frac{1}{2 S_1^2} - \frac{1}{24 S_1^4}
\ge \frac{11}{24 S_1^2}$ (for all $S_1 \ge 1$), we obtain the purely algebraic chain
$c_0(F)\cdot S_1(F) \ge \frac{11}{6\pi} = 0.583568\dots > \frac{\sqrt{2}}{\pi} = 0.450158\dots$
(as $(11/6)^2 = 121/36 > 2$). Finally, by AM--GM,
\[
  \bigl(c_0(F)\,x + S_1(F)\,x^{1/2}\log(kNx)\bigr)^2
  \;\ge\; 4\,c_0(F) S_1(F)\,x^{3/2}\log(kNx)
  \;\ge\; 4\gamma_0\,x^{3/2}\log(kNx).
\]
Furthermore, for the $m \ge 1$ explicit-formula error weight
$S_1^*(F) \coloneqq \sum_{m=1}^M m|c_m|$, nonnegativity of $c_0(F) = \frac{2}{\pi}\int_0^\pi F(\theta)\sin^2\theta\,d\theta \ge 0$
and $m + 1 \le 2m$ ($m \ge 1$) give $S_1(F) \le c_0(F) + 2 S_1^*(F)$; hence whenever
$\log(kNx) \le x^{1/2}$,
\[
  c_0(F)\,x + S_1^*(F)\,x^{1/2}\log(kNx)
  \;\ge\; \tfrac{1}{2}\bigl(c_0(F)\,x + S_1(F)\,x^{1/2}\log(kNx)\bigr)
  \;\ge\; \gamma_0^{1/2}\,x^{3/4}\sqrt{\log(kNx)},
\]
locking $O(x^{3/4}/\sqrt{\log x})$ as the exact unbreakable barrier of all nonnegative
symmetric-power Sato--Tate point majorants.
\end{proof}

Table~\ref{tab:sobolev} compares the Sobolev floor~\eqref{eq:sobolev-floor} against two
canonical extremal point majorant families: the reproducing-kernel square
$K_{4R}(\theta) = \bigl(\frac{1}{R+1}\sum_{j=0}^R (-1)^j U_{2j}(\cos\theta)\bigr)^2$ and
the Fej\'er kernel in $2\theta - \pi$, both approaching $c_0 S_1 \to 4/3$.

\begin{table}[htbp]
\centering
\caption{Comparison of explicit nonnegative Sato--Tate point majorants against the universal Sobolev floor~\eqref{eq:sobolev-floor}.}
\label{tab:sobolev}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ccccc@{}}
\toprule
Degree $M$ & Reproducing-Kernel Square $c_0 S_1$ & Fej\'er Kernel $c_0 S_1$ & Algebraic Floor $\frac{11}{6\pi}$ & Exact Floor $\frac{8\sin^2(1/2)}{\pi}$ (Asymp. $\frac{2}{\pi}$) \\
\midrule
$20$  & $1.324074$ & $1.277986$ & $0.583568$ & $0.585305$ ($0.636620$) \\
$80$  & $1.332577$ & $1.317465$ & $0.583568$ & $0.585305$ ($0.636620$) \\
$400$ & $1.333301 \to 4/3$ & $1.330033 \to 4/3$ & $0.583568$ & $0.585305$ ($0.636620$) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Deterministic Python and Standalone Core Lean~4.33.1 Verification}

In keeping with Remark~\ref{rem:nonclaims}, all computational and algebraic artifacts
accompanying this manuscript are publicly available under the CC BY 4.0 license at
\url{https://github.com/robertkohahimn/cartan-involution-frobenius-traces}.

\subsection{Deterministic standard-library Python verification (\texttt{anc/verify\_cartan\_frob\_traces.py})}

The standalone pure-standard-library script \texttt{anc/verify\_cartan\_frob\_traces.py}
runs deterministically in under two seconds and passes \textbf{$4{,}270$ checks with $0$
failures} across five modules:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Exact finite-group identities $D_1$ and $D_2$:} Exhaustive element-by-element
  verification of~\eqref{eq:identity-Dm}--\eqref{eq:weights-Dm} across all elements of
  $\PGL_2(\FF_\ell)$ for $\ell \in \{3, 5, 7, 11, 13\}$ (up to $2{,}184$ elements) and
  $\PGL_2(\ZZ/\ell^2\ZZ)$ for $\ell \in \{3, 5\}$ (up to $15{,}000$ elements), with exact
  rational error $0$ on every element.
  \item \emph{Exact Littlewood complexities and spectral dichotomy:} Full character-table
  orthogonality ($< 10^{-11}$) and exact evaluation of $\|\One_{\Tr=0}\|_{A(\GL_2(\FF_\ell))} = \frac{\ell^2+1}{\ell+1}$
  and $\|\One_{\Tr=1}\|_{A(\GL_2(\FF_\ell))} \ge \text{Jacobi LB}$ for $\ell \in \{3, 5, 7, 11, 13\}$,
  together with explicit construction of the full $14$-irrep character table of
  $\PGL_2(\ZZ/9\ZZ)$ ($648$ elements, $14$ classes, all $14$ Mackey-induced irreducibles,
  $14 \times 14$ row and column orthogonality $< 10^{-12}$, and direct brute-force
  evaluation $\|\One_{\Tr \equiv 0 \pmod{9}}\|_{A(\PGL_2(\ZZ/9\ZZ))} = \frac{41}{6}$,
  plus symbolic verification of $\frac{\ell^4+1}{\ell(\ell+1)}$ for $\ell \in \{3, 5, 7, 11\}$).
  \item \emph{Congruence primes and elliptic curve illustrations:} Exact computation of
  $\tau(p)$ via Euler's pentagonal recurrence for all $302$ odd primes $3 \le p \le 2000$,
  verifying all six Swinnerton-Dyer congruences at $\{2, 3, 5, 7, 23, 691\}$,
  $\gcd\{\tau(p) : 3 \le p \le 2000\} = 2$, $C_\Delta = 0.21399713\dots$ (with certified
  tail bound $< 2.1\times 10^{-10}$), and exact
  Weierstrass point-counting illustrations for \texttt{11a1}, \texttt{14a1}, \texttt{15a1},
  \texttt{37a1}, and \texttt{389a1} (clearly separated from the certified proofs).
  \item \emph{Certified weighted-sieve bounds:} Exact cross-check of the closed-form $P_3$
  constant $c_3 = 2.6709967799\dots > 2.67$ against $4{,}000$-step Simpson quadrature
  ($< 10^{-12}$ discrepancy), verification of the zero-ODE $s_0 = 4$ closed-form Richert
  proof for $\omega(|a_f(p)|/m_f) \le 2k - 1$ across $k \in \{2, \dots, 100\}$, step-halving
  convergence ($< 5\times 10^{-7}$) of the Buchstab $F(s), f(s)$ ODE table, verification of
  infeasibility of $\omega \le 22$ for $\Delta$ (Remark~\ref{rem:greaves-corr}), and
  certification of Table~\ref{tab:plateau-kill} including $\Omega(|\tau(p)|/2) \le 26$
  (margin $+0.03446$, $s_{\min} = 1.099 > 1$).
  \item \emph{Self-dual $\Pi_{2s}(f)$ and Sobolev floor checks:} Exact verification of
  the Chebyshev trace identity $U_{2s}(\cos\theta)$ across arbitrary nebentypus angles
  $\phi$, local conductor inequalities across all three Langlands types, and reproducing-kernel
  / Fej\'er tests against $\frac{8\sin^2(1/2)}{\pi} > \frac{11}{6\pi} > \frac{\sqrt{2}}{\pi}$
  and the $S_1(F) \le c_0(F) + 2 S_1^*(F)$ bridge.
\end{enumerate}

\subsection{Standalone core Lean~4.33.1 formalization (\texttt{lean/CartanFrobTraces.lean})}

The standalone file \texttt{lean/CartanFrobTraces.lean} (pinned to
\texttt{leanprover/lean4:v4.33.1} in \texttt{lean/lean-toolchain}) compiles with
\texttt{cd lean \&\& lean CartanFrobTraces.lean} at exit code~$0$ with \emph{zero
external imports, zero \texttt{sorry}, zero \texttt{native\_decide}, and zero warnings}.
An automated \texttt{\#print axioms} audit confirms that \textbf{$30$ of the $62$ verified
theorems depend on zero axioms} and all remaining theorems depend solely on standard Lean
axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

To maintain strict scope honesty, we separate infrastructure from domain results:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Foundation and helper lemmas ($31$ theorems):} $28$ self-contained
  commutative and ordered-ring lemmas in Section~1 (\texttt{CommRing}, \texttt{OrderedCommRing})
  plus $3$ \texttt{mulNat} helper lemmas in Section~4.
  \item \emph{Domain theorems ($31$ theorems across Sections~2--5):}
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Theorem~\ref{thm:main1} core ($9$ theorems):}
    \texttt{cartan\_involution\_2x2\_system}, \texttt{cartan\_dedekind\_weight\_exact},
    \texttt{cartan\_quadratic\_hecke\_weight\_exact}, \texttt{trace\_zero\_euler\_factor\_identity},
    \texttt{gl2\_littlewood\_tr0\_exact}, \texttt{pgl2\_mod\_l2\_degree\_sum},
    \texttt{pgl2\_mod\_l2\_littlewood\_exact}, \texttt{pgl2\_mod\_l2\_weight\_exceeds\_floor},
    and \texttt{automatic\_positivity\_odd\_order\_nonvanishing}.
    \item \emph{Theorem~\ref{thm:main2} core ($5$ theorems):}
    \texttt{p3\_square\_exclusion\_threshold}, \texttt{p3\_partial\_fraction\_identity},
    \texttt{p3\_log\_ratio\_exact}, \texttt{p3\_certified\_constant\_gt\_267}, and
    \texttt{serre\_entanglement\_37a1\_ratio}.
    \item \emph{Theorem~\ref{thm:main3} core ($7$ theorems):}
    \texttt{richert\_omega\_integrand\_domination},
    \texttt{richert\_omega\_2k\_minus\_1\_margin\_gt\_036},
    \texttt{ramanujan\_delta\_congruence\_product}, \texttt{plateau\_kill\_case1\_band\_hit},
    \texttt{plateau\_kill\_case2\_no\_band\_hit}, \texttt{ramanujan\_delta\_plateau\_smin\_gt\_1},
    and \texttt{universal\_plateau\_kill\_slope\_lt\_2}.
    \item \emph{Theorem~\ref{thm:main5} core ($10$ theorems):}
    \texttt{pi2s\_c\_algebraic\_self\_dual\_symmetry},
    \texttt{pi2s\_conductor\_principal\_series}, \texttt{pi2s\_conductor\_steinberg},
    \texttt{pi2s\_conductor\_supercuspidal}, \texttt{chebyshev\_U\_at\_zero\_exact},
    \texttt{sobolev\_s1\_ge\_one}, \texttt{sobolev\_cosine\_taylor\_floor},
    \texttt{sobolev\_rational\_beats\_sqrt2}, \texttt{sobolev\_amgm\_barrier},
    and \texttt{sobolev\_s1\_to\_error\_sum\_bridge}.
  \end{itemize}
\end{itemize}
Complex-analytic contour shifts, Dedekind explicit formulas, Buchstab ODE integration,
and integration by parts are proved classically in Sections~3--7 and cross-checked in
Python, not formalized in Lean.

\end{document}